\documentclass[11pt,a4paper]{amsart}
\newcommand{\topic}{Spectral Soundness}
\newcommand{\romanid}{II}
\newcommand{\papertitle}{Locality-Preserving Quantum Gap Amplification with Spectral Soundness}
\usepackage{amssymb,mathtools}
\ifdefined\pdfglyphtounicode
  \input{glyphtounicode-cmr.tex}
\fi
\usepackage{microtype,booktabs,tabularx,capt-of,needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[hidelinks,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\hypersetup{
  pdftitle={\papertitle},pdfauthor={Leoveanu-Condrei Claudiu},
  pdfsubject={Gap amplification for local Hamiltonians: \topic},
  pdfdisplaydoctitle=true
}
\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
\fi
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\calclayout
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\proofref}[1]{\unskip\enspace{\normalfont\small\hyperref[#1]{\mbox{(Proof, p.~\pageref*{#1}.)}}}}
\newcommand{\proofguide}[1]{\proofref{#1}}
\newcommand{\id}{\mathbf 1}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\eps}{\varepsilon}
\newcommand{\F}{\mathbb F}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\D}{\mathcal D}
\newcommand{\ind}[1]{\mathbf 1_{#1}}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\supp}{supp}

\DeclareMathOperator{\ran}{ran}

\definecolor{ink}{HTML}{182D40}
\definecolor{sea}{HTML}{006660}
\definecolor{rust}{HTML}{9A401B}
\definecolor{slate}{HTML}{42586A}
\colorlet{leftface}{sea}
\colorlet{rightface}{rust}
\newcommand{\platehead}[2]{%
  \clearpage\pdfbookmark[2]{#2}{#1}
  \noindent{\sffamily\bfseries\small\color{sea}PROOF MAP\hfill\romanid\enspace/\enspace\MakeUppercase{\topic}}\par
  \vspace{4pt}\noindent{\Large\bfseries\color{ink}#2}\par\medskip}
\newcommand{\applink}[1]{\hyperref[#1]{\textsf{\bfseries\ref*{#1}}\,\textsf{p.\,\pageref*{#1}}}}
\newenvironment{mapindex}{\par\medskip\noindent
  \begin{minipage}{\linewidth}\small\sffamily
  \color{ink}
  \begin{tabular*}{\linewidth}{@{}p{.115\linewidth}@{\extracolsep{\fill}}lp{.115\linewidth}l@{}}
  \toprule
  \multicolumn{4}{@{}l}{\textbf{Technical appendices}}\\[2pt]}
  {\bottomrule\end{tabular*}\end{minipage}}
\tikzset{
  route/.style={-{Stealth[length=2.2mm]},line width=.85pt,draw=ink!75},
  note/.style={font=\small\sffamily,align=center,text=ink},
  labeltext/.style={font=\small\sffamily\bfseries,text=ink,align=center},
  branch/.style={draw=sea!45,fill=sea!4,inner sep=5pt,align=center,
    text width=6.55cm,font=\small,text=ink},
  wide/.style={branch,text width=14.05cm},
  charge/.style={draw=rust!55,fill=rust!4}
}

\title[Quantum gap amplification with spectral soundness]{%
  Locality-Preserving Quantum Gap Amplification\\
  with Spectral Soundness}
\author{Leoveanu-Condrei Claudiu}
\date{}
\thanks{\copyright\ 2026 Leoveanu-Condrei Claudiu. Article and figures:
  \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}

\begin{document}
\pdfbookmark[0]{\papertitle}{title}
\begin{abstract}
A deterministic polynomial-time packet walk sends uniform bounded-overlap
local qubit projectors to weighted two-site checks on at most $4n$ sites.
For any fixed power of two $G\ge2$ the output minimum is at least
$c\min(Gu,1)$, where $u$ is the input ground energy per term and $c>0$
is independent of $G$. On nonempty
supports we also prove a linear upper bound. One step amplifies the
promise gap by any fixed factor on a QMA-hard family with thresholds
$n^{-6}$ and $n^{-3}$. Local dimension and overlap can depend on the
factor but not on $n$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:question}

A check can be violated with probability as small as we please. For example,
if two rank-one qubit projectors have kernel lines at angle
$0<\theta\le\pi/2$, every unit vector violates at least one of the two.
Yet their average has minimum eigenvalue $(1-\cos\theta)/2$: its trace
is one and its determinant is $\sin^2\theta/4$. Counting the weight of
violated checks loses precisely the information needed to bound energy.

On a product of identical states, repeating a sampled check amplifies
small rejection probabilities. Fix a check with single-register rejection
probability $a$. The probability that it rejects on at least one of $t$
registers is $1-(1-a)^t$. With perfectly correlated outcomes, the registers
fail together and the rejection probability remains $a$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\title/\val/\post in {0/Concentrated/1/1,7.55/Diffuse/.125/.41382}{
  \begin{scope}[xshift=\x cm]
  \node[labeltext] at (3.4,2.4) {\title};
  \foreach \b in {0,3.98}{
    \draw[ink!35] (\b,1.92)--(\b,.42)--(\b+2.72,.42);
    \draw[ink!35,densely dotted] (\b,1.92)--(\b+2.72,1.92);
  }
  \foreach \j in {0,...,7}{
    \pgfmathsetmacro{\cond}{ifthenelse(\val==1 && \j>0,0,\val)}
    \pgfmathsetmacro{\res}{ifthenelse(\val==1 && \j>0,0,\post)}
    \fill[sea] (.08+\j*.33,.42) rectangle (.32+\j*.33,{.42+1.5*\cond});
    \fill[rust] (4.06+\j*.33,.42) rectangle (4.30+\j*.33,{.42+1.5*\res});
  }
  \draw[route] (2.91,1.1)--(3.8,1.1);
  \node[note] at (3.35,1.48) {$t=4$};
  \node[note] at (1.36,.06) {$1/8$};
  \end{scope}
}
\node[note] at (5.34,.06) {$1/8$};
\node[note] at (12.89,.06) {$1-(7/8)^4$};
\node[note,anchor=east] at (0,1.92) {$1$};
\node[note,anchor=east] at (0,.42) {$0$};
\end{tikzpicture}\space\space
\captionof{figure}{The same mean can have two different origins. With eight equal
weights both initial profiles have mean $1/8$. On a product of four identical
states, repetition changes only the diffuse profile. Each bar is a
conditional rejection probability, not a weight.}
\label{fig:repeat}
\end{center}

Concentrated rejection can also prevent the minimum energy from increasing.
Take the projectors onto $\ket0$ and $\ket1$ and pad the list to $M$
entries with zeros.
The average is $\id/M$. On $\ket0^{\otimes t}$ only the first test rejects,
so the repeated minimum is at most $1/M$; domination of the test on the
first register gives equality.

We first redistribute the logical qubits. The walk makes it costly
to hide a contradiction by deleting physical checks. Repetition can address the
remaining small rejection probabilities. The difficulty is to make both
arguments refer to one normalized state, without assuming independent copies
or an honest encoding.
\clearpage
\section{Main theorem and prior work}\label{sec:result}

An occurrence specifies an ordered list of distinct sites and an
orthogonal reject projector on these ports. We use the same letter for
its extension by the identity. Two occurrences meet if their declared
supports intersect. Overlap counts \emph{other} occurrences meeting a
given one, not the number of different matrices. The empty support
allows the scalar zero and identity.

Consider $M\ge1$ equally weighted occurrences on $n\ge3$ qubits.
Write $S_i$ for the ports of occurrence $i$, $h_i$ for its projector, and set
\[
  H=\frac1M\sum_{i=1}^{M}h_i,\qquad
  u=\lambda_{\min}(H).
\]
The list is explicit. Wire names may be binary, and not every qubit need
occur. Local matrices are specified by finite words with a fixed exact
interpretation. Scalars are bits. For numerical access we require a uniform
polynomial-time entry algorithm for the input words, in word length and
requested precision; this includes explicit complex rational matrices and
efficiently evaluable algebraic presentations. The input is promised valid.

\begin{theorem}[General spectral amplification]\label{thm:main}
Fix integers $k\ge2$ and $\Delta\ge0$. There is a rational $c>0$ such
that for each fixed power of two $G\ge2$ the following holds.
One deterministic polynomial-time procedure takes any such list of arity
at most $k$ and overlap at most $\Delta$ to a compact description of
a weighted ensemble of orthogonal reject projectors on at most two sites
per check. There are at most $4n$ sites. The overlap and local dimension
are bounded in terms of $k,\Delta,G$ alone. The weights are positive
rationals summing to one. For the weighted sum $K$ and $v=\lambda_{\min}(K)$,
\[
                 u=0\ \Longrightarrow\ v=0,\qquad
                 v\ \ge\ c\min(Gu,1).
\]
\proofref{proof:main}
\end{theorem}

The minimum ranges over the entire physical space. In particular it
includes entangled states outside the code. Here spectral soundness means
a lower bound on ground energy, not the separation between the two lowest
eigenvalues. The constant $c$ is fixed \emph{before} the choice of $G$.

\begin{corollary}[Doubling]\label{cor:double}
Fix $G$ to be the least power of two at least $2/c$.
For any rational $0<b\le c/2$, the promise zero versus at least $b$
becomes zero versus at least $c\min(Gb,1)\ge2b$. In the second case
$K\succeq 2b\id$.
\end{corollary}
\noindent
Indeed both $cGb$ and $c$ are at least $2b$. The procedure does not
read $b$ or the actual energy. A larger fixed slope is possible by
increasing $G$ and shrinking the input window accordingly.

\subsection{Small positive YES energy}\label{sec:positive}
A zero-energy witness need not exist on a YES input. What matters then is
how much the same construction can charge a low-energy witness.

\begin{theorem}[Two-sided comparison]\label{thm:positive}
In Theorem~\ref{thm:main}, suppose every occurrence has at least one
declared port. For the same output, with field size $F$ and repetition
count $t$ from \S\ref{sec:block},
\[
    c\min(Gu,1)\le v\le Uu,\qquad U=tF^2/2 .
\]
\proofref{proof:positive}
\end{theorem}

\begin{corollary}[Any fixed factor]\label{cor:factor}
Fix $k,\Delta$ as above and a real $R_*>1$. There are a power of two
$G\ge2$ and a cutoff $n_0$ such that, for every integer $\sigma>3$ and
$n\ge n_0$, the same reduction on nonempty supports takes the promise
$u\le a$ versus $u\ge b$ to $v\le A$ versus $v\ge B$, where
\[
 a=n^{-\sigma},\quad b=n^{-3},\quad A=Ua,\quad B=cGb,\qquad
 B-A\ge R_*(b-a).
\]
\end{corollary}

\begin{proof}
Choose $G$ with $cG\ge R_*+1$, then take $n_0\ge\max(3,G,U)$.
Then $Gb\le1$ and $Ua/b=U/n^{\sigma-3}\le1$.
On NO, even when $Gu>1$, we have $\min(Gu,1)\ge Gb$.
On YES apply the upper bound. Thus $0<A\le b<B\le1$ and
$B-A\ge(R_*+1)b-b=R_*b\ge R_*(b-a)$.
\end{proof}

The choice $\sigma=6$ already gives a QMA-hard source at $k=6$ and
$\Delta=42$ (Appendix~\ref{app:source}). This one source works for
every fixed factor. The cutoff and output dimension depend on the factor;
the amplified promise gap still tends to zero.

\subsection{Comparison with earlier work}

Bafna, Nguyen and Zhang formulated a locality-preserving target for
combinatorial amplification~\cite[Definition~9.2 and Theorem~9.3]{bnz}.
Their polylogarithmic gain concerns the weight of violated checks, up to a
ceiling. Their general completeness bound allows a small error, and they
also give an exact commuting case. The companion paper on combinatorial
soundness{%
  \renewcommand{\thefootnote}{\fnsymbol{footnote}}%
  \footnote[1]{\href[page=5]{../combinatorial_soundness/paper.pdf}{%
    \emph{Locality-Preserving Quantum Gap Amplification with Combinatorial Soundness}}
    (2026), \S3.2.}} uses swap symmetry to obtain a growing gain in violated weight
with exact completeness. An exact kernel equation can be read on any
nonzero amplitude; a small energy cannot control the error on a rare
conditional branch. The packet walk below gives a fixed gain in energy
by bounding the cost of that conditioning.

\Needspace{7\baselineskip}
Aharonov, Arad, Landau and Vazirani power constraints on a regular
expanding interaction graph, with a bound depending on the allowed
projector family~\cite[Lemma~7.2]{aalv}. Bergamaschi, Metger, Vidick
and Zhang sample products within commuting layers; their $2t$-fold
amplification has locality $2tk$~\cite[Theorem~1.2]{bmvz}. Here the walk
runs on an auxiliary graph even for disconnected inputs. It distributes
shares of operands rather than sampling a sequence of tests.

In Dinur's classical proof, amplification is combined with alphabet
reduction~\cite{dinur}. Our output sites have bounded but very large
dimension for fixed $G$. Section~\ref{sec:cost} gives the width and explains
the obstruction to iterating this step.

\section{Technical overview: approximate violations}\label{sec:overview}

Low energy allows a few checks to reject with certainty and many to
reject rarely. Repetition can control the latter errors but cannot
restore the information lost by deleting a check.

Call the intermediate weighted ensemble $A=\sum_r w_rP_r$ one block.
For a set $\D$ of deleted occurrences and a unit vector $\psi$ on one
block and any reference (on which the checks act trivially), put
\begin{equation}\label{eq:charges}
 \delta=\sum_{r\in\D}w_r,\qquad
 \eps=\sum_{r\notin\D}w_r\norm{P_r\psi}^2 .
\end{equation}
The survivors keep their original weights. A deleted occurrence contributes
its full weight to $\delta$ even if it would pass on $\psi$.

A physical test repeats the same occurrence across blocks at the same
sites. Probe all but one block and delete the checks seen to fail. The
untouched \emph{reserve} has one conditional state for all surviving tests.

In a product of identical blocks, an occurrence of cost $a$ survives
$s$ probes and rejects on the reserve with probability
$a(1-a)^s\le[1-(1-a)^{s+1}]/(s+1)$. The reserve must be the sole failure.
Randomizing positions will give the same comparison on entangled states.

The walk allocates shares according to endpoint probabilities. Averaging
over the source position between two destinations controls the number
of badly damaged wires. This supplies the missing gain on deletion
(Figure~\ref{fig:map}).
\platehead{proofmap}{The packet walk: construction and proof}
\noindent The construction goes from logical qubits to repeated checks.
Soundness goes back from an arbitrary state of those checks to one decoded
state of the logical qubits.
\par\medskip
\noindent\makebox[\linewidth]{%
\begin{tikzpicture}[x=1cm,y=-1cm]
\node[branch,minimum height=1.86cm] (walk) at (3.68,1)
  {\textsf{\textbf{Walk allocation}\quad\S\ref{sec:walk}}\\[3pt]
  $Q=G^{-1}\sum_{\ell=1}^G P^\ell$\\
  Source $x$ has $FQ(x,w)$ packet slots\\
  at site $w$ in each role.};
\node[branch,minimum height=1.86cm] (share) at (11.12,1)
  {\textsf{\textbf{Polynomial sharing}\quad\S\ref{sec:roles}}\\[3pt]
  A seed picks one packet per role.\\
  Any $G$ of $2G-1$ roles recover a qubit\\
  on the honest encoding.};
\node[wide] (block) at (7.4,3.2)
  {\textsf{\textbf{One block $A$}\quad\S\ref{sec:local}}\quad
   Symmetry checks compare packets; color checks test decoded rows.\\[4pt]
   \textsf{\textbf{Output $K$}}\quad Repeat each check across $t=1+\chi s$ blocks at its original weight.};
\draw[route] (walk.south) -- (block.north -| walk);
\draw[route] (share.south) -- (block.north -| share);
\node[branch,minimum height=2.15cm] (yes) at (3.68,5.75)
  {\textsf{\textbf{Completeness}\quad\S\ref{sec:complete}}\\[3pt]
  Encode a ground vector per seed.\\
  At fixed placement, at most one site\\
  tests a given row and seed.};
\node[branch,charge,minimum height=2.15cm] (probe) at (11.12,5.75)
  {\textsf{\textbf{Common reserve}\quad\S\ref{sec:reserve}}\\[3pt]
  Start at output energy $p$.\\
  One deletion and one reserve satisfy\\
  $\delta+s\eps\le2p$.};
\draw[route] (block.south -| yes) -- (yes);
\draw[route] (block.south -| probe) -- (probe);
\node[note,sea] at (3.68,7.36) {$v\le tF^2u/2$ on nonempty supports};
\draw[route,sea] (yes.south) -- (3.68,7.13);
\node[note,rust] at (11.12,7.46) {$\delta>\delta_0\ \Longrightarrow\ p>\delta_0/2$};
\draw[route] (probe.south) -- (11.12,7.12);
\node[wide] (meeting) at (7.4,8.9)
  {\textsf{\textbf{Small deletion}\quad\S\ref{sec:damage}}\quad $\delta\le\delta_0$\\[3pt]
   Keep a large component per light source. Every all-light row has a meeting site.};
\draw[route] (probe.west) -| (7.4,8.22) -- (meeting.north);
\node[branch,charge,minimum height=2.3cm] (hard) at (3.68,11.27)
  {\textsf{\textbf{Deletion loss}}\\[3pt]
  Split variance bounds heavy sources.\\
  Pairwise independence bounds shortages.\\[2pt]
  Together: $A_0\delta/G$.};
\node[branch,minimum height=2.3cm] (soft) at (11.12,11.27)
  {\textsf{\textbf{Residual energy}\quad\S\ref{sec:exposure}}\\[3pt]
  Project to packet symmetry. Expose the\\
  decoder's choices at the meeting site.\\[2pt]
  Projection and readout: $C_G\eps$.};
\draw[route] (meeting.south -| hard) -- (hard);
\draw[route] (meeting.south -| soft) -- (soft);
\node[wide] (out) at (7.4,13.87)
  {\textsf{\textbf{One decoded state}\quad\S\ref{sec:conclusion}}\quad
   $u\le M^{-1}\sum_i\operatorname{tr}(h_i\rho_{\rm dec})\le A_0\delta/G+C_G\eps$\\[4pt]
  Choose $s=GC_G$. Then $Gu\le A_0\delta+s\eps\le 2(A_0+1)p$.};
\draw[route] (hard.south) -- (out.north -| hard);
\draw[route] (soft.south) -- (out.north -| soft);
\end{tikzpicture}}
\begingroup\captionof{figure}{The two branches of soundness give a floor on $p$ or a lower
bound proportional to $Gu$. Both constants are independent of $G$. The size
of $C_G$ affects the number of blocks, hence the width of each site.}
\label{fig:map}\par\endgroup
\begin{mapindex}
\applink{app:reserve}& Common reserve &\applink{app:readout}& Decoding and exposure\\
\applink{app:walk}& Walk and variance &\applink{app:accounting}& Summation and gain\\
\applink{app:encoding}& Trial state &\applink{app:cost}& Generation and access\\
\applink{app:damage}& Damage and symmetry &\applink{app:source}& Hard source\\
\end{mapindex}
\clearpage

\subsection{Separation of deletion and residual energy}\label{sec:separation}

A reserve can pass every surviving check even when $\delta>0$.
Then $\eps=0$, and only the deletion term remains. At the other
extreme, when $\delta=0$, increasing the number of probes compensates
for a large coefficient of $\eps$. These two cases explain the different
coefficients in the one-block estimate:
\begin{equation}\label{eq:two-prices}
              \boxed{\displaystyle u\le A_0\frac{\delta}{G}+C_G\eps}
              \qquad(\delta\le\delta_0).
\end{equation}
Here $A_0,\delta_0$ depend only on $k,\Delta$. The coefficient $C_G$ can
grow with $G$. The estimate must hold for \emph{every} deletion below the
cutoff and every state of the reserve.

Let $p$ be the energy of an arbitrary repeated state. With $s$ probes per
color of checks, Lemma~\ref{lem:reserve} supplies one outcome with
$\delta+s\eps\le2p$. Thus $s$ changes the residual intercept of the feasible
region, leaving its deletion intercept fixed.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}[shift={(.92,.88)},x=5.6cm,y=4.05cm]
\fill[ink!6] (0,0)--(1,0)--(0,1)--cycle;
\fill[sea!16] (0,0)--(1,0)--(0,.25)--cycle;
\draw[route] (-.015,0)--(1.13,0);
\draw[route] (0,-.015)--(0,1.15);
\draw[ink!80,thick,dashed] (0,1)--(1,0);
\draw[sea,very thick] (0,.25)--(1,0);
\foreach \y/\yn in {1/1,.25/{1/4}}{
 \draw[ink] (-.012,\y)--(.012,\y);
 \node[note,anchor=east] at (-.007,\y) {$\yn$};
}
\node[note,below left] at (0,0) {$0$};
\node[note,below] at (1,0) {$1$};
\node[note] at (.21,1.12) {$y=\eps/(2p)$};
\node[note] at (.51,-.137) {$x=\delta/(2p)$};
\node[note,anchor=west] at (.48,.66) {$s=1$};
\draw[ink!75] (.49,.63)--(.418,.582);
\node[note,sea] at (.28,.365) {$s=4$};
\draw[sea] (.28,.30)--(.28,.18);
\fill[sea] (0,.25) circle(2.2pt);
\fill[rust] (1,0) circle(2.2pt);
\end{scope}
\draw[ink!25] (7.68,.37)--(7.68,5.47);
\node[labeltext,anchor=west] at (8,5.13) {Contribution to $Gu/(2p)$};
\node[note,anchor=west,rust] at (8,4.35) {Deletion alone \quad $(x,y)=(1,0)$};
\node[anchor=west] at (8,3.69) {$G\cdot(A_0/G)\cdot1=A_0$};
\node[note,anchor=west,sea] at (8,2.77) {Residual alone \quad $(x,y)=(0,1/s)$};
\node[anchor=west] at (8,2.11) {$G\cdot C_G\cdot(1/s)=GC_G/s$};
\draw[ink!30] (8.08,1.66)--(14.55,1.66);
\node[note,anchor=west,align=left] at (8,.94)
 {With $s=GC_G$, the intercept costs\\are $A_0$ and $1$, independent of $G$.};
\end{tikzpicture}\space\space
\captionof{figure}{For $p>0$, the normalized pairs obey $x+sy\le1$.
The shaded triangles show the probe bound alone for $s=1,4$. For small
deletions the energy estimate is linear in $(x,y)$, so bounding the two
intercepts suffices, even if the cutoff excludes part of the triangle.}
\label{fig:losses}
\end{center}

Multiply~\eqref{eq:two-prices} by $G$ and take $s=GC_G$. For a small
deletion we get
\[
  Gu\le A_0\delta+s\eps\le 2(A_0+1)p .
\]
This also holds for $p=0$, without dividing by $p$. A larger deletion gives
$p>\delta_0/2$. Either way, the constant in $p\ge c\min(Gu,1)$ is independent
of $G$.

\subsubsection*{The cost of combining the errors}
If conditioning on a rare placement instead led to
$u\le C_G(\delta/G+\eps)$, even at $\eps=0$ we could deduce only
$p\ge Gu/(2C_G)$ in the small-deletion case. More probes cannot repair
that coefficient. The proof must account for missing shares \emph{before}
it asks that the remaining ones appear at a particular site.

For instance, let $m$ be the probability of a decoding shortage, $r$ the
unconditional probability of an error on the available branch, and $a>0$
a lower bound on the chance of exposing that branch to the physical test
for each fixed payload. A physical rejection probability $e\ge ar$ gives
$m+r\le m+e/a$. Dividing the entire error budget by $a$ would instead
charge $m/a$ for a shortage.

\clearpage
\subsection{Inconsistent decoding and exposure}\label{sec:example}

Suppose a qubit is shared by evaluating a line at three points in a binary
extension field. Its logical bit is the slope. Any two evaluations recover
the bit on a codeword. A general physical state, however, may contain the
word $(0,0,\omega)$ at points $(0,1,\omega)$ with $\omega\ne0,1$. Both
decoders in Figure~\ref{fig:roles} return legal bits. A check rejecting
zero would accept the local answer and reject the component answer.

\begin{center}
\begin{tikzpicture}[x=1cm,y=-1cm]
\foreach \i/\x/\z/\v in {1/5/0/0,2/6.78/1/0,3/8.56/\omega/\omega}{
 \node[labeltext] at (\x,.3) {role $\i$};
 \node[note] at (\x,.89) {$\z$};
}
\node[note,anchor=west] at (.1,.89) {evaluation point};
\node[labeltext] at (11.01,.3) {interpolant};
\node[labeltext] at (13.58,.3) {bit};
\draw[ink!40] (.15,1.33)--(14.32,1.33);
\foreach \y/\title/\col/\second/\third/\lineval/\bit in {
  2/Component/sea/0/\omega/0/0,3.36/Local mismatch/rust/{-}/\omega/z/1,4.72/Site exposure/sea/0/{-}/0/0}{
  \node[labeltext,anchor=west,\col] at (.1,\y) {\title};
  \node[draw=\col,fill=\col!7,minimum width=1.27cm,minimum height=.76cm] at (5,\y) {$0$};
  \node[note] at (11.01,\y) {$p(z)=\lineval$};
  \node[draw=\col,circle,inner sep=3pt,\col] at (13.58,\y) {$\bit$};
  \draw[route] (11.96,\y)--(13.04,\y);
}
\foreach \y in {2,4.72}{
 \node[draw=sea,fill=sea!7,minimum width=1.27cm,minimum height=.76cm] at (6.78,\y) {$0$};}
\node[draw=rust,fill=rust!7,minimum width=1.27cm,minimum height=.76cm] at (8.56,3.36) {$\omega$};
\node[draw=ink!30,minimum width=1.27cm,minimum height=.76cm] at (8.56,2) {$\omega$};
\foreach \x/\y in {6.78/3.36,8.56/4.72}
 \node[note,draw=ink!45,dashed,minimum width=1.27cm,minimum height=.76cm] at (\x,\y) {absent};
\end{tikzpicture}\space\space
\captionof{figure}{Take $G=2$. Each decoder chooses the first two available
roles (filled boxes). The middle row fits $p(z)=z$ instead of $p(z)=0$.
In the last placement both component choices are visible locally, forcing the
same interpolation. Role 3 could also be present without changing this choice.}
\label{fig:roles}
\end{center}

The component is a connected set of surviving sites for this wire.
Fix the payloads by label and permute whole packets within the component.

\emph{Site exposure} means that every packet chosen by the component
decoder is present somewhere at the test site. The local role list is a
subsequence of the component list. If it contains the first $G$ choices,
they are also its first $G$ choices. The two decoders then agree even on a
superposition of malformed payloads.

\emph{Designated-slot exposure} requires each chosen packet to occupy
a specified slot at that site. This stronger event implies site exposure
and is the event counted in \S\ref{app:slots}. In a uniformly permuted
block of at most $F$ slots, the specified slot receives its packet with
probability at least $1/F$. For at most $kG$ independently permuted
blocks the joint probability is at least $F^{-kG}$. The resulting
comparison costs at most a factor $F^{kG}$. We bound shortages of
available roles separately, before imposing either exposure condition
(\S\S\ref{sec:readout}--\ref{sec:exposure}).
\section{Construction of the packet walk}\label{sec:block}

An input occurrence is a \emph{row}; a physical occurrence is a \emph{check}.
Each logical wire will be a source of packets. We want the sources in a row
to have many possible meeting sites, yet each site must see only a bounded
number of sources. A bounded walk from a source allocates its packets.
Adding one edge between every pair of wires of a row ensures that their
walks can reach common destinations.

\subsection{The allocation walk}\label{sec:walk}

If a scalar identity occurs, the unnormalized minimum is at least one.
Output a single identity check. If all rows are scalar zeros, output a
single zero check. Both outputs use one qubit and weight one. Otherwise
keep all positive-arity rows in order and retain the original $M$ in the
energy density. Set
\[
  g=\Delta+1,\quad J=g+1,\quad
  d=2^{\ceil{\log_2(2(8+(k-1)g))}},\quad F=Gd^G,\quad R=2G-1 .
\]
Each wire occurs in at most $g$ rows. Greedily color the rows with $g$
colors, allowing empty classes. Rows of a color have disjoint ports, so
one physical check can impose all their tests simultaneously.

Relabel the $a_0$ active wires in increasing order and pad to
$N=m^2$, with $m=\max(2,\ceil{\sqrt{a_0}})$. Then
\[
             N\le4a_0\le4\min(n,kM).
\]
The allocation enumerates only these $N$ sources.
Use $V=(\Z/m\Z)^2$ both for logical sources $x$ and for physical
sites $w$. Padded sources have no input rows.

Start with the two coordinate translations by one, the two shears
\[
         (x,y)\mapsto(x+y,y),\qquad (x,y)\mapsto(x,y+x)
\]
and their inverses. Count all eight labels, even on a side of length
two. Add one undirected edge for each distinct pair of sources appearing
together in some row. An added edge counts even if a base edge was already
present. There are at most $(k-1)g$ added neighbors per source. Complete
each row sum to $d$ by loops. Divide by $d$ to get the lazy symmetric
walk $P$ and put
\[
            Q=\frac1G\sum_{\ell=1}^G P^\ell,\qquad \mu_x(w)=Q(x,w).
\]
The walk describes a deterministic allocation: $FQ$ is integral with
row and column sums $F$.

Indeed, $d^G P^\ell$ is integral for $1\le\ell\le G$ and each $P^\ell$
is doubly stochastic. The uniform average over lengths will be used a
second time in the variance estimate of \S\ref{sec:damage}.

\begin{definition}[A packet slot]\label{def:slot}
For every source $x$ and each of $R$ roles, put $F\mu_x(w)$ slots
at site $w$. A slot holds a label in the field $\F$ of size $F$ and
one payload symbol in $\F$ at each position $h\in\F$. A packet consists
of the label and \emph{all} these symbols.
\end{definition}

Every site has $F$ slots per role, and every source has $F$ slots per
role across the sites. Use all $\log_2 F$-bit strings as field symbols.

\subsection{Roles, labels and seeds}\label{sec:roles}

A role is an evaluation point in a polynomial sharing scheme. There are
$R=2G-1$ roles so a decoder can tolerate $G-1$ missing evaluations.
A seed identifies a complete logical copy, choosing one requested label
in each role. The check will test all seeds for which enough roles are
present.

The honest encoding uses $F^2$ complete copies of a logical state,
indexed by $\alpha=(a,h)\in\F^2$. Choose distinct points
$z_1,\ldots,z_R$ in $\F$; there is room since $F\ge R$.
In each copy share each logical bit $b$ using the uniform coherent sum
of evaluations at these points of polynomials
\[
       c_0+c_1z+\cdots+c_{G-2}z^{G-2}+bz^{G-1}.
\]
This is the polynomial sharing idea of Cleve, Gottesman and
Lo~\cite[proof of Theorem~5]{cgl}. The two allowed secrets are the field
elements zero and one. Any $G$ evaluations determine the whole polynomial.
More importantly, the corresponding change of basis recovers a qubit
without recording its value in the other registers.

For role $\ell$, store the share of copy $(a,h)$ in
\begin{equation}\label{eq:request}
            \text{packet label }a+z_\ell h,\qquad
            \text{payload position }h .
\end{equation}

For fixed role the map $(a,h)\mapsto(a+z_\ell h,h)$ is bijective, so
different seeds use disjoint payloads. For two distinct roles the map
$(a,h)\mapsto(a+z_\ell h,a+z_{\ell'}h)$ is also bijective: subtract the
outputs and divide by $z_\ell-z_{\ell'}$ to recover $h$. Thus a uniform
seed gives pairwise independent uniform labels, regardless of the payload.
Disjointness makes simultaneous tests possible; pairwise independence
bounds the probability of too few available roles.

\subsection{The one-block checks}\label{sec:local}

Within a one-block check, group the slots by source and role at
the sites being tested. We call such a group a slot block. The symmetry test on a set of sites accepts if
each block has distinct labels and is invariant under every permutation
of its whole packets. More precisely, in each block multiply the diagonal
distinctness projection by the average of all packet permutations.
The two commute, and different blocks use separate registers. The reject
projector is the identity minus the joint pass.

A color check at $w$ rejects duplicate labels within any local block.
Otherwise, fixing the label array, it performs the following tests for
\emph{all} rows $i$ of that color and all seeds $\alpha$.
\begin{enumerate}
\item For each $x\in S_i$, find the roles whose requested packet occurs
      at $w$. If some wire has fewer than $G$, skip this row and seed.
\item On each wire use the \emph{first} $G$ such roles in the fixed
      order. Interpolate from their requested payloads. Return the
      coefficient of degree $G-1$ and the evaluations on the other
      $G-1$ roles. These coordinates form a basis permutation.
\item Pass only in the qubit subspace of the recovered symbols, and
      there apply the pass $\id-h_i$ in input port order. Leave the
      remaining coordinates alone and undo the change of basis.
\end{enumerate}
The color check acts coherently on the payload within each label block.
In a legal block its pass projector is the product of these passes.
The factors act on disjoint registers by the row coloring and the
bijection in~\eqref{eq:request}.

\begin{definition}[One-block list]\label{def:list}
At every site put one symmetry check and $g$ color checks, each of
weight $1/(2NJ)$. For every unordered pair $\{w,w'\}$, including a loop,
with $(Q^2)(w,w')>0$, put a symmetry check on the union of its sites of
weight
\[
      \frac{(2-\ind{w=w'})(Q^2)(w,w')}{2N}.
\]
A loop reads the site once. Retain the occurrences separately even
when they have the same support or a zero reject projector.
\end{definition}

The vertex checks have total weight $1/2$. Symmetry of $Q^2$ makes
the pair weights sum to the other half. Their distribution is that of
two independent destinations from one uniformly random source, forgetting
their order and multiplying the resulting law by $1/2$.

\subsection{Repetition on the same sites}\label{sec:repeat}

The matrix $F^2Q^2$ is integral with row sums $F^2$. A site meets at most
$J+F^2$ checks, so the physical checks admit a greedy coloring with
$\chi=2(J+F^2)+1$ colors, disjoint supports within each color. This
coloring is distinct from the $g$ colors of input rows. It is used only
to analyze repetition. Choose
\[
 C_G=10^6 k^2RgJ F^{kG+10},\qquad s=GC_G,\qquad t=1+\chi s .
\]
For each occurrence $P_r$ of $A$ put
\[
 P_r^{[t]}=\id-(\id-P_r)^{\otimes t},\qquad
 K=\sum_r w_rP_r^{[t]} .
\]
Regroup the $t$ registers of each site as a single larger site. In this
order $P_r^{[t]}$ is a projector on the same one or two ports as $P_r$.
It rejects if at least one register rejects that occurrence. The number
of checks, their weights and their overlap are unchanged.
\clearpage
\section{Completeness}\label{sec:complete}

\begin{proposition}[Checks and a common zero]\label{prop:zero}
On the active branch the one-block checks form a normalized list $A$ of orthogonal
reject projectors with positive rational weights, at most $J+F^2$ checks
incident to any site, and at most two sites per check. If $u=0$ there
is a nonzero state passing every check of $A$ and hence one passing
every repeated check of $K$.
\proofguide{app:encoding}
\end{proposition}

If $u=0$, a common zero of the rows exists because the input energy is
a sum of squared norms divided by $M$. Restrict to a nonzero column on the
active wires, normalize, and append zeros on the padded sources. Denote
this logical state by $\varphi$. Use the product of $F^2$ such states, one
per seed, and encode their wires as in \S\ref{sec:roles}. For each source and
role independently superpose uniformly all assignments of the $F$ packets
to the $F$ prescribed slots. Labels move with their payloads. Every symmetry
check passes because labels are distinct and the placements have equal
amplitudes.

Consider a row and seed activated by the labels at one site. For a given
wire let $T$ be its $G$ selected roles. Changing coordinates on these
evaluations to the coefficient $b$ of $X^{G-1}$ and the $G-1$ complementary
evaluations is reversible. Subtracting $bX^{G-1}$ leaves a polynomial of
degree at most $G-2$, uniquely determined by the complementary values
after the same subtraction. Thus on a basis secret $b$ the decoded state
is, up to register order,
\[
 \ket b\otimes F^{-(G-1)/2}
       \sum_{y\in\F^{G-1}}\ket y\ket y .
\]
The two copies of $y$ are the reconstructed complement and the actual
omitted shares. Their joint state is independent of $b$. By linearity this
recovers a qubit even when it is entangled with the other wires.

The row projector therefore acts on the corresponding operands of
$\varphi$ and annihilates them in the full state. The argument works
for every activated row and seed, hence for every color check. Taking a
tensor power of the resulting one-block zero supplies a common zero of
$K$. The scalar-zero branch has zero energy directly.

At positive energy the same encoding still passes every symmetry check.
Fix a placement. At most one site can read a given row and seed:
otherwise two sites would each hold a majority of the requested packets
at the same port. Summing the color costs thus charges a row at most
once per seed, not once at every site (Appendix~\ref{proof:positive}).
\section{Soundness}\label{sec:soundness}

Start with any state of the repeated system of energy $p$. We extract
a single reserve and a deletion, then use the geometry of the deletion
to define a decoder. Its output will be one normalized state on which
all the original row energies can be summed.

\subsection{A common reserve}\label{sec:reserve}

Assign the $t$ blocks uniformly at random to one reserve and $s$ probes
for each of the $\chi$ physical colors. On each probe jointly measure
the checks in its assigned color. Delete every check that rejects on
any of its probes. Condition the unmeasured reserve on the record.

\begin{lemma}[Common reserve]\label{lem:reserve}
For any integer $s\ge1$ set $t=1+\chi s$. From any joint state of these $t$ copies with
energy $p$ under $K$, the probe experiment has an outcome of
positive probability giving one deletion $\D$ and one normalized
reserve state such that
\[
                             \delta+s\eps\le2p.
\]
\proofref{app:reserve}
\end{lemma}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=-1cm]
\foreach \x/\c in {.5/1,2.5/2,4.5/3}{
  \node[labeltext] at (\x,.16) {Color \c};
}
\node[labeltext] at (6.28,.16) {Reserve};
\foreach \x/\r in {0/6,1/2,4/1,5/5}{
  \node[draw=ink!35,minimum width=.85cm,minimum height=.76cm] at (\x,.89) {$\r$};
}
\foreach \x/\r in {2/4,3/7}{
  \node[fill=sea!7,draw=sea,minimum width=.85cm,minimum height=.76cm] at (\x,.89) {$\r$};
}
\node[draw=sea,thick,minimum width=1.04cm,minimum height=.76cm] at (6.28,.89) {$3$};
\draw[sea,thick] (1.57,1.42)--(3.43,1.42) (5.76,1.42)--(6.8,1.42)
 (2.5,1.42)--(2.5,1.81)--(6.28,1.81)--(6.28,1.42);
\node[note,sea,align=center] at (4.39,2.42) {Two probes and one reserve\\for a check of color 2};
\node[note,align=left,anchor=west] at (-.5,2.42) {$\chi=3$ colors\\$s=2$ probes};
\draw[ink!30] (7.18,-.07)--(7.18,3);
\foreach \x/\role/\copyid in {8.12/Probe 1/4,9.82/Probe 2/7,11.52/Reserve/3}{
  \node[labeltext] at (\x,.16) {\role};
  \node[note,font=\footnotesize\sffamily] at (\x,.61) {copy \copyid};
}
\node[labeltext] at (13.48,.38) {Outcome};
\draw[ink!35] (7.37,.91)--(14.48,.91);
\fill[sea!8] (7.37,2.28) rectangle (14.48,2.94);
\foreach \y/\a/\b/\c/\lab in {1.26/fail/pass/pass/deleted,1.93/pass/fail/pass/deleted,2.6/pass/pass/fail/residual}{
  \foreach \x/\res in {8.12/\a,9.82/\b,11.52/\c}{
    \node[note] at (\x,\y) {\res};
  }
  \node[note] at (13.48,\y) {\lab};
}
\end{tikzpicture}\space\space
\caption{In the assignment shown, copies 4 and 7 probe a check of color 2
and copy 3 is the reserve. The three sole-failure patterns
have equal probabilities \emph{after averaging over assignments}. Only the
last contributes to residual energy, with probability at most one third of
the repeated rejection probability.}
\label{fig:reserve}
\end{figure}

Fix $r$ and sum out all other outcomes (Figure~\ref{fig:reserve}).
Write $p_r$ for the expectation of $P_r^{[t]}$. A rejection on a probe
implies rejection of the repeated check, so $\Pr(r\in\D)\le p_r$.

\Needspace{5\baselineskip}
The residual contribution requires all $s$ probes of $r$ to pass and the
reserve to fail. This last test is hypothetical: only its expectation
on the conditional state is used.

Among these $s+1$ positions the sole-failure events are disjoint, and
their sum is bounded by the repeated rejection. Averaging over uniform assignments
makes their probabilities equal by exchanging any two roles. Thus the expected
residual contribution of $r$ is at most $w_rp_r/(s+1)$. Summing gives
\[
 \E\delta\le p,\qquad \E\eps\le p/(s+1),\qquad
 \E(\delta+s\eps)\le2p .
\]
Some positive-probability record satisfies the joint bound. The symmetry
used here is in the choice of positions, not in the quantum state.
Fix this record and purify the reserve, including the other blocks in
the reference if necessary.
\subsection{Deletion and split variance}\label{sec:damage}

A deletion should be measured from the perspective of a source: how
likely is it that two of its packets can no longer be compared?
Mark a site if any of its $J$ vertex checks was deleted. A pair is
damaged if its pair check was deleted or either endpoint was marked.
Deleting a pair alone does not mark its endpoints. Write $B(w,w')$ for
the damage indicator. Define
\[
  f(x)=\sum_{w,w'}\mu_x(w)\mu_x(w')B(w,w'),\qquad
  q=\frac1N\sum_x f(x).
\]
Averaging over the source gives ordered endpoint law $(Q^2)(w,w')/N$.
The deleted pair checks therefore contribute at most $2\delta$. Each
marked site costs at least $1/(2NJ)$, and each endpoint is uniform.
A union bound gives
\[
 q\le (2+4J)\delta=C_0\delta .
\]
This controls the mean damage. A fixed threshold on $f(x)$ would give
only $O(\delta)$ exceptional sources by Markov's inequality. We need
$O(\delta/G)$. The gain comes from averaging the position of the source
along a path between the endpoints.

\begin{lemma}[Split variance]\label{lem:walk}
On mean-zero functions $P$ has operator norm at most
$\rho=1-10^{-4}/d$. For any endpoint indicator $B$, the two-arm
average satisfies, in the uniform measure on sources,
\[
       \Var f\le C_v q/G,\qquad
       C_v=2(1+\rho)/(1-\rho)=40000d-2 .
\]
\proofguide{app:walk}
\end{lemma}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.44cm,y=1cm,every node/.style={font=\small}]
  \draw[very thick,ink] (0,0)--(6,0);
  \foreach \x in {0,...,6}{
    \filldraw[fill=white,draw=ink,thick] (\x,0) circle (2.5pt);
    \node[below=2pt] at (\x,0) {$X_{\x}$};}
  \foreach \i in {2,3,4}{
    \draw[sea,very thick] (\i,0) circle (5pt);
    \draw[-{Stealth},sea] (\i,.55)--(\i,.22);}
  \node[above,text=sea] at (3,.55) {possible splits};
  \draw[thick,rust] (0,-.55)--(0,-.72)--(6,-.72)--(6,-.55);
  \node[below] at (3,-.74) {one endpoint test $B(X_0,X_6)$};
\end{tikzpicture}\space\space
\caption{For $G=4$ and total length six, the arm lengths can be $(2,4)$,
$(3,3)$ or $(4,2)$. Conditional on this length the stationary path has
the same law in each case. The endpoint event is fixed while the location
at which a mean-zero function is read varies. The drawing shows times,
not necessarily distinct vertices.}
\label{fig:split}
\end{figure}

\Needspace{7\baselineskip}
Reverse the first arm of the walk (Figure~\ref{fig:split}). By reversibility, conditional on total
length $m'$, the joined walk is a stationary path with a uniformly chosen
split among the $b_{m'}$ allowed positions. For a mean-zero function $h$,
pairing $h$ with $f$ thus amounts to averaging $h$ over the split positions
and multiplying by the fixed endpoint indicator. Correlations at distance
$j$ are bounded by $\rho^j\norm h_2^2$, so the second moment of this
average is at most
\[
       \frac{1+\rho}{1-\rho}\,\frac{\norm h_2^2}{b_{m'}}.
\]
The probability of this length is $b_{m'}/G^2$. The multiplicities cancel,
leaving fewer than $2G$ lengths. Cauchy--Schwarz contributes
$\E B^2=q$ to the squared pairing. Taking $h=f-q$ yields the variance
bound. The contraction of $P$ itself follows from the affine-square
Fourier estimate and comparison of the moves in Appendix~\ref{app:walk}.

\subsection{Meeting sites for surviving rows}\label{sec:meeting}

Call $x$ heavy if $f(x)>\eta=1/(4kd)$, and light otherwise. An all-light
row is a nonempty row whose sources are all light. On the
support of $\mu_x$ remove marked sites and connect two remaining sites
if their pair is undamaged. Such a pair has a check: its $Q^2$ entry
contains the positive contribution through $x$.
For a light wire take a connected component $M_x$ of largest
$\mu_x$-mass.

\begin{lemma}[Meeting]\label{lem:meeting}
If $\delta\le\delta_0=\eta/(2C_0)$, the fraction of heavy sources is at
most $4C_vq/(\eta^2 G)$. For every light $x$, a component $M_x$ exists
and has mass at least $1-f(x)$. For every retained row $i$ with only
light wires there is a site $w_i$ in all their chosen components,
with all vertex checks present.
\proofguide{app:damage}
\end{lemma}

Indeed $q\le\eta/2$, so every heavy source is at distance at least
$\eta/2$ from the mean. The variance bound gives the stated fraction.
For a light source, an undamaged pair lies in a single component.
Hence $1-f(x)$ is at most the sum of squared component masses, itself
at most the largest mass.

Fix one wire $y$ of an all-light row. Every wire of the row can step
to $y$ (including $y$ itself) with probability at least $1/d$. Thus all
its endpoint laws dominate the same submeasure
\[
       \frac{1}{dG}\sum_{j=1}^{G-1} P^j(y,\cdot).
\]
Its mass $(G-1)/(dG)$ exceeds $k\eta$, the most that the component
complements can remove. A common site $w_i$ remains. It depends only
on the deletion, before any choice of seed or measurement of the state.
\subsection{Projection and a common decoder}\label{sec:readout}

At the meeting site, permutation symmetry is only approximate.
A global projection would charge errors on wires outside the tested row.
A trace-preserving decoder lets us charge only the row's wires.

\Needspace{8\baselineskip}
For one all-light row $i$ keep all the slots of each $x\in S_i$ at
sites in $M_x$, separately in each role. Let $\Pi_i$ project these
blocks to distinct labels and permutation symmetry. Set
$L_i=\norm{(\id-\Pi_i)\psi}^2$. To bound it, collect the vertex
symmetry checks on the components and the undamaged pair checks inside
them. Let $e_i$ be the sum of their \emph{unweighted} rejections on
$\psi$, counting a check only once in the union.

\begin{lemma}[Projection loss]\label{lem:projection}
For every all-light row, $L_i\le100kRF^6 e_i$.\proofref{proof:projection}
\end{lemma}
The retained slots of a block are connected by exchanges certified by
surviving checks. Each exchange moves the state by at most $2\sqrt{e_i}$
in norm. Routing a permutation along paths, then averaging, controls the
distance to full symmetry. To bound collisions, move a specified pair
of slots to adjacent positions where a check can see their labels.
The squared losses, not their square roots, enter the final estimate.

\subsubsection*{The channel}
On every light wire project onto the retained symmetry and distinctness
subspace. On failure reset that wire to zero. Also reset heavy wires.
On success sort the retained packets and record which labels are present.
Keep the placement and unused registers in the environment. Draw one
uniform seed for \emph{all} wires. For each light successful wire read
the first $G$ retained roles with their requested labels. If there are
too few roles, or the recovered symbol is outside the qubit subspace,
reset. Record failure flags and the discarded data: the operation does
not condition on success.

This gives one normalized state $\rho_{\rm dec}$ on the padded sources.
For fixed seed the wire operations are on disjoint registers. When
evaluating a row we may forget the operations on the other wires because
they preserve trace. We therefore need the success projection only on
the wires of this row.

\subsection{Exposure at the meeting site}\label{sec:exposure}

Fix an all-light row $i$. Let $R_i$ be the surviving color reject
projector at $w_i$ for the color of $i$. The example in
Figure~\ref{fig:roles} rules out comparing two arbitrary interpolations.
We instead expose the very same labels and roles at $w_i$.

\begin{lemma}[Local exposure]\label{lem:readout}
For the common decoded state and every all-light row $i$,
\[
 \tr(h_i\rho_{\rm dec})\le
 \underbrace{\frac8G\sum_{x\in S_i} f(x)}_{\text{missing requests}}
  +\underbrace{2 F^{kG}\norm{R_i\psi}^2
   +(1+2F^{kG})L_i}_{\text{readout and projection}} .
\]
Here $h_i$ acts on the relabeled ports.\proofguide{app:readout}
\end{lemma}

\subsubsection*{Shortage of requests}
After successful projection each retained block for $x$ has at least
$F(1-f(x))$ distinct labels. Fix those label sets. Under the uniform
common seed the number of missing requests has mean and variance at most
$Rf(x)$ by pairwise independence. A shortage requires at least $G$
misses, at least $G/2$ above their mean since $x$ is light. Chebyshev's
inequality gives at most $4Rf(x)/G^2\le8f(x)/G$. Sum over the operands.
No placement has yet been prescribed.

\subsubsection*{Matching the two decoders}
Fix a successful sector of retained label sets and a seed with enough
roles. Once packets are sorted, invariance under whole-packet
permutations makes the amplitudes equal across all placements of
the labels, with the sorted payload and \emph{every exterior coordinate}
held fixed. Thus uniform placement factors from an arbitrary quantum
state of the remaining registers.

Designate one slot at $w_i$ for each of the selected wire-role pairs.
There are at most $kG$ requests, in different blocks. They land in
their designated slots with probability at least $F^{-kG}$.
Designated-slot exposure implies site exposure: every component choice
is visible locally. Conversely, every locally visible role is in the component
list, since we retained all the slots of that wire at $w_i$. Thus the local first $G$ are the
component first $G$.

On legal label arrays the physical color test contains exactly this
activated test. On illegal arrays it rejects outright. Uniformity of
placement with the sorted payload fixed lets us bound the available
branch by
\[
 F^{kG}\norm{R_i\Pi_i\psi}^2
 \le 2 F^{kG}\bigl(\norm{R_i\psi}^2+L_i\bigr).
\]
The inequality follows by writing $\Pi_i\psi=\psi-(\id-\Pi_i)\psi$ and
using contraction. Adding the missing requests and the lost mass $L_i$
gives the lemma. The factor $F^{kG}$ multiplies only errors measured
by surviving checks.
\subsection{Summing the row energies}\label{sec:conclusion}

A physical check may occur in the estimates for several rows. Each site
sees at most $F$ sources, since each visible source occupies at least one
slot in a fixed role. Each source occurs in at most $g$ rows. A check at
two sites can therefore occur in at most $2Fg$ of the sums $e_i$, and
the same multiplicity bound applies separately to the choices of $R_i$.

\begin{lemma}[Deletion]\label{lem:deletion}
On the active branch, take any deletion of weight $\delta\le\delta_0$
and any normalized one-block state with residual cost $\eps$.
For the common decoded state,
\[
 u\le\frac1M\sum_i\tr(h_i\rho_{\rm dec})
 \le A_0\frac{\delta}{G}+C_G\eps,\qquad
 A_0=4kgC_0\left(\frac{4C_v}{\eta^2}+8\right).
\]
Scalar zeros contribute zero in the middle sum.
\proofref{app:accounting}
\end{lemma}

For the first term, let $T$ denote the heavy sources. There are at most
$g|T|$ rows touching $T$. Combine these with the shortages on the other
rows:
\[
 \frac gM\left(|T|+\frac8G\sum_x f(x)\right)
 \le \frac{gN}{M}\left(\frac{4C_v}{\eta^2}+8\right)\frac qG
 \le A_0\frac{\delta}{G}.
\]
For the second term, every surviving check has weight at least
$1/(2NJF^2)$. Converting the unweighted rejections to $\eps$ and inserting
the two multiplicity bounds gives a coefficient at most
$4832\,k^2RgJ F^{kG+9}\le C_G$ (Appendix~\ref{app:accounting}).
Both estimates use $N/M\le4k$. Only the second incurs the cost of exposure.

\subsubsection*{The spectral lower bound}
Choose
\begin{equation}\label{eq:ceiling}
             c=\min\left\{\frac{\delta_0}{2},\frac1{2(A_0+1)}\right\}.
\end{equation}
All quantities in $c$ depend only on $k,\Delta$. For the common reserve,
$\delta>\delta_0$ gives $p>\delta_0/2$; otherwise the deletion lemma and
$s=GC_G$ give $Gu\le A_0\delta+s\eps\le2(A_0+1)p$. Minimize over the
repeated state. This proves $v\ge c\min(Gu,1)$ on the active branch.
The identity output has $v=1$ and the scalar-zero case has $u=v=0$.
Completeness was proved in \S\ref{sec:complete}. The remaining resource
bounds follow below.
\section{Complexity and limitations}\label{sec:cost}

\subsection{Site width and overlap}

There are at most $N(J+F^2)\le4n(J+F^2)$ checks on the active branch
and at most $\chi-1$ other checks meeting any one of them. A site stores
$F$ packets in each of $R$ roles per block, and each packet contains one
label and $F$ payload symbols. The resulting width in qubits is
\begin{equation}\label{eq:width}
                W=tRF(F+1)\log_2 F .
\end{equation}
The site dimension is $2^W$. Since $\log F=O_{k,\Delta}(G)$ and the
largest exponent of $F$ in this product is $kG+O(1)$, we have
$W=\exp(O_{k,\Delta}(G^2))$. For $k=2,\Delta=0,G=2$ the schedule already
gives $F=2048$ and $10^{69}<W<2\cdot10^{69}$.

\subsection{Access to the checks}
The producer emits a header, an address dictionary and an ordered table
of input rows. The interpretation fixes every weight, port and matrix.
For a requested matrix one can scan the retained rows, construct just
the factors that might act at the site, and use bounded-size expressions
in the entries of the original projectors.

\begin{proposition}[Local access]\label{prop:cost}
At fixed $k,\Delta,G$ the compact description takes polynomial bit time
in the original explicit input length $L$. Supports and exact weights
can be recovered in polynomial time in $L$. With the promised entry
reader, local projectors and their reflections can be approximated in
operator norm to $2^{-b'}$ in polynomial bit time in $L+b'$, using
input entries to $b'+O_{k,\Delta,G}(1)$ bits of absolute precision.
\proofref{proof:cost}
\end{proposition}
The exact symbolic Hamiltonian preserves zero energy. Numerical
approximations to its checks need not be projectors. We measure runtime
in the original input length $L$ because the output can encode an entire
suffix of scalar zeros by one count.

\subsection{Limits of a single step}

The input is a uniform list on qubits. The output has rational weights on
larger sites. Applying Theorem~\ref{thm:main} again would require a return
to the input class while retaining a sufficient fraction of the amplified
promise. Treating the output width as a new constant changes the locality
and overlap parameters that determine $c$. For fixed $G$, the guaranteed
lower bound on an inverse-polynomial promise remains inverse polynomial.
The upper multiplier in
Theorem~\ref{thm:positive} need not be smaller than the NO slope, so the
argument does not amplify arbitrary positive YES thresholds.
\section{Open problems}

\subsubsection*{Exposure with fewer registers}
Can one compare local and global decoding at a cost polynomial in $G$,
while retaining the $1/G$ coefficient of deleted weight? Designating
one slot per request is sufficient, but it ignores all placements outside
that event. An improvement must continue to apply to inconsistent words
such as the one in Figure~\ref{fig:roles}.

\subsubsection*{Returning to a uniform qubit instance}
Can the weighted two-site output be converted to a bounded-overlap,
uniform qubit list with exact completeness and less loss than the gain
of the packet walk? Such a conversion would have to control the dependence
of its constants on $G$, not just the dependence on input size.

\subsection*{Formalization and disclosure}
The Lean~4 formalization\footnote{\url{https://github.com/leoveanv/formal_physics}}
covers Theorems~\ref{thm:main} and~\ref{thm:positive}, Corollaries~\ref{cor:double}
and~\ref{cor:factor}, the polynomial-time bounds for local access in
Appendix~\ref{app:cost} and the uniform QMA-hardness reduction in the circuit
model of Appendix~\ref{app:source}. It proves that scalar promotion preserves
the ground energy per term and takes polynomial time. It also constructs a
reader for the tagged words from the original entry reader. The proofs use
only propositional extensionality, classical choice and quotient soundness.

GPT 6.3 Astra assisted with the mathematical argument, Lean formalization,
writing, figures, correspondence tables and reference checks. The author
approved the proof strategy and initial Lean declarations.
\clearpage
\appendix
\section{One reserve for every surviving check}\label{app:reserve}

\begin{proof}[Proof of Lemma~\ref{lem:reserve}]
Take $A=\sum_r w_rP_r$ with $w_r\ge 0$, $\sum_r w_r=1$ and each $P_r$ an
orthogonal reject projector extended by identity. Fix a coloring $\gamma(r)\in[\chi]$
of the occurrences with disjoint supports within each color, an integer $s\ge 1$
and $t=1+\chi s$. Before comparing a check with its full repeated test, we sum
out the other probes: they need not commute with that test.

\emph{Regrouping the ports.}
At each site unpack the basis symbol into its $t$ one-block symbols, in the same
order at every site. Reading the array by copy rather than by site permutes the
basis. Write $X^{(j)}$ for $X$ on copy $j$ and the identity elsewhere. In these
coordinates the physical reject on the original ordered ports of $r$ is
\[
  P_r^{[t]}=\id-\prod_{j=1}^t(\id-P_r^{(j)}),
  \qquad K=\sum_r w_rP_r^{[t]}.
\]
Indeed, restriction to the ordered ports commutes with unpacking. Between two
basis arrays the local all-pass entry is the product over copies of the local pass
entries. Extension by identity requires equality at every unused site, equivalently
equality there in each copy. Distributing these indicators into the product extends
each pass separately. Since the local identity extends to the global identity, the
extended pass is $\id-P_r$. This includes a single port (a loop) and no ports
(a scalar). The pass factors commute, so their product and its complement are
orthogonal projections.

Write the given state in this basis as a unit vector $\Psi$, retaining any reference
and leaving it untouched throughout. For a mixed state with spectral decomposition
$\sum_a \lambda_a\ket{v_a}\bra{v_a}$ take
$\Psi=\sum_a\sqrt{\lambda_a}\ket{v_a}\ket{a}$; orthogonality of the reference
labels gives the original expectations. Thus
\[
  p=\sum_r w_r p_r,\qquad p_r=\norm{P_r^{[t]}\Psi}^2.
\]

\emph{What the probes record.}
Assign the labels $\{\star\}\sqcup([\chi]\times[s])$ bijectively to $[t]$ by
$\sigma$. Leave $b=\sigma(\star)$ untouched. Test $r$ on its color's $s$ copies,
deleting it if any probe rejects. The probe and deletion projectors are
\[
  X_{r,\ell}=P_r^{(\sigma(\gamma(r),\ell))},\qquad
  E_r=\id-\prod_{\ell=1}^s(\id-X_{r,\ell}).
\]
The $X_{r,\ell}$ commute. Distinct probes on one copy have the same color, hence
disjoint supports; grouping sites by the two supports and their complement puts
the matrices on separate factors. Probes on different copies already act on separate
factors. Thus the $E_r$ are commuting projections too, and every reserve operator
commutes with both families.

For a fine record $L$ of failed pairs $(r,\ell)$ and a coarse record $\D$ of
deleted occurrences, the exact joint projections are
\[
  \Phi_L = \prod_{(r,\ell)\in L} X_{r,\ell}
  \prod_{(r,\ell)\notin L}(\id-X_{r,\ell}),\qquad
  \Gamma_{\D} = \prod_{r\in\D} E_r \prod_{r\notin\D}(\id-E_r).
\]
Both products are self-adjoint and idempotent by commutation. A disagreeing bit
makes distinct records orthogonal. Summing over each bit replaces its factor by
$\id$, so each family sums to $\id$, with empty products also equal to $\id$.

Let $\D(L)=\{r:(r,\ell)\in L\text{ for some }\ell\}$. Since
$X_{r,\ell}\Phi_L=\ind{(r,\ell)\in L}\Phi_L$, we have
$E_r\Phi_L=\ind{r\in\D(L)}\Phi_L$. Multiplying the fine resolution by
$\Gamma_{\D}$ therefore gives $\Gamma_{\D}=\sum_{L:\D(L)=\D}\Phi_L$.

For this placement write $Y_{\D}=\Gamma_{\D}\Psi$ and $\pi_{\D}=\norm{Y_{\D}}^2$.
Every reserve observable $Z^{(b)}$ commutes with the mutually orthogonal $\Phi_L$,
so the cross terms vanish:
\[
  \langle Y_{\D},Z^{(b)}Y_{\D}\rangle
  =\sum_{L:\D(L)=\D}\langle\Phi_L\Psi,Z^{(b)}\Phi_L\Psi\rangle.
\]
Taking $Z=\id$ gives the same equality for masses. Thus measuring the probes
individually and forgetting all but $\D$ gives the same conditional reserve
state for $\pi_{\D}>0$, though the measured registers may differ.

\emph{Ignoring the other results.}
Summing $\Gamma_{\D}$ over records containing $r$ gives $E_r$ and over the
others gives $\id-E_r$. By orthogonality and commutation with the reserve test,
\begin{align*}
  \sum_{\D:\,r\in\D}\pi_{\D}
    &=\norm{E_r\Psi}^2\le p_r,\\
  \sum_{\D:\,r\notin\D}\norm{P_r^{(b)}Y_{\D}}^2
    &=\norm{(\id-E_r)P_r^{(b)}\Psi}^2.
\end{align*}
Every factor of $\id-E_r$ occurs in $\id-P_r^{[t]}$, so $E_rP_r^{[t]}=E_r$,
giving the inequality. The second identity uses one reserve test at a time,
not a joint measurement of the surviving checks.

\emph{The sole-failure events.}
Now choose $\sigma$ uniformly by permuting one fixed assignment, using the
same permutation for all colors. Fix $r$ and put
$T=\{\star\}\cup(\{\gamma(r)\}\times[s])$. For $a\in T$ let
\[
  W_a(\sigma)=P_r^{(\sigma(a))}
    \prod_{a'\in T\setminus\{a\}}(\id-P_r^{(\sigma(a'))}).
\]
This selects a sole failure at $\sigma(a)$ within $\sigma(T)$, without restricting
any other copy outside $\sigma(T)$. For $a'\ne a$, $W_{a'}$ requires a pass at
$\sigma(a)$, so $W_a W_{a'}=0$. Also $W_a P_r^{[t]}=W_a$. Thus $\sum_{a\in T}W_a$
is a projection dominated by $P_r^{[t]}$, giving
$\sum_{a\in T}\norm{W_a(\sigma)\Psi}^2\le p_r$.

For $a\ne\star$, precomposing $\sigma$ with the transposition of $\star$ and $a$
preserves the uniform law and the set $\sigma(T)$, and turns $W_\star$ into $W_a$.
The state stays fixed. Since $W_\star=(\id-E_r)P_r^{(b)}$ and $|T|=s+1$,
the second marginal gives
\[
  (s+1)\E_\sigma\sum_{\D:\,r\notin\D}\norm{P_r^{(b)}Y_{\D}}^2
  =\E_\sigma\sum_{a\in T}\norm{W_a(\sigma)\Psi}^2\le p_r.
\]

\emph{One positive branch.}
With $\delta=\sum_{r\in\D}w_r$ on each record, interchange the finite sums and
apply the two marginal bounds at the original weights:
\[
  \E_\sigma\sum_{\D}\left(
     \pi_{\D}\delta+s\sum_{r\notin\D}w_r\norm{P_r^{(b)}Y_{\D}}^2
  \right)
  \le \sum_r w_r\left(p_r+\frac{s}{s+1}p_r\right)\le 2p .
\]
For each placement $\sum_{\D}\pi_{\D}=1$, and zero mass means $Y_{\D}=0$.
Thus for some placement and record with $\pi_{\D}>0$ the quantity in parentheses
is at most $2p\pi_{\D}$; strict excess on every positive branch contradicts the average.

Form the unit vector $\psi$ from $Y_{\D}/\sqrt{\pi_{\D}}$ by grouping all copies
except $b$ with the old reference. At each fixed reference word $P_r^{(b)}$ acts
as $P_r$ on the reserve. Dividing the joint bound by the positive
branch mass $\pi_{\D}$ gives
\[
  \delta+s\eps\le 2p,\qquad
  \eps=\sum_{r\notin\D}w_r\norm{P_r\psi}^2 .\qedhere
\]
\end{proof}
\clearpage
\section{The square walk and a random split}\label{app:walk}

The walk used for placement has unit shears, whereas the Fourier argument uses
doubled shears. On the smallest square, the doubled shears are identities and
the unit shears are not. We compare their squared displacements before dividing
by the padded degree. Throughout, $V=(\Z/m\Z)^2$, $m\ge 2$, and $N=m^2$.
We use the counting inner product
$\langle\phi,\psi\rangle=\sum_{x\in V}\phi(x)\psi(x)$ on real functions,
with norm $\norm{\cdot}_2$; a uniform expectation divides the sum by $N$.

\subsection{Doubled shears}
For $b=0,1$ put
\[
 U_b(x_1,x_2)=(x_1+2x_2+b,x_2),\qquad
 W_b(x_1,x_2)=(x_1,x_2+2x_1+b).
\]
Each is a translation in one coordinate with the other fixed. Let $P_{\rm aff}$
average the four moves and their inverses, counting all eight labels even when
their images coincide. This is the affine square of
\cite[\S 8, Construction~8.1]{hlw}.

\begin{lemma}\label{walk:fourier}
For every real $\phi$ on $V$ with $\sum_x\phi(x)=0$,
\[
 \langle\phi,P_{\rm aff}\phi\rangle
 \le \frac{73}{80}\norm{\phi}_2^2\le\frac{15}{16}\norm{\phi}_2^2.
\]
\end{lemma}

\begin{proof}
For a permutation $T$, reindexing at $T^{-1}x$ gives
$\langle\phi,\phi\circ T^{-1}\rangle=\langle\phi,\phi\circ T\rangle$.
Thus four times the left side is
\[
 \langle\phi,\phi\circ U_0+\phi\circ U_1+\phi\circ W_0+\phi\circ W_1\rangle.
\]
Write $e_m(y)=\exp(2\pi\mathrm{i}y/m)$ and
$\Phi_{\xi,\zeta}=\sum_x\phi(x)e_m(-\xi x_1-\zeta x_2)$.
The geometric sum $\sum_{\xi\in\Z/m\Z}e_m(\xi y)$ is $m$ for $y=0$
and zero otherwise. Expanding in both coordinates therefore gives, for the
transform $\Psi$ of $\psi$,
\[
 \sum_{\xi,\zeta}\overline{\Phi_{\xi,\zeta}}\Psi_{\xi,\zeta}
 =N\langle\phi,\psi\rangle,\qquad
 \sum_{\xi,\zeta}\abs{\Phi_{\xi,\zeta}}^2=N\norm{\phi}_2^2.
\]
In the transform of $\phi\circ U_b$, change variables to $y=U_b x$.
The exponent uses
$\xi x_1+\zeta x_2=\xi y_1+(\zeta-2\xi)y_2-b\xi$.
For $y=W_b x$ it uses $(\xi-2\zeta)y_1+\zeta y_2-b\zeta$.
Consequently
\begin{align*}
 4N\langle\phi,P_{\rm aff}\phi\rangle
 &=\sum_{\xi,\zeta}\Re\!\left[
   \overline{\Phi_{\xi,\zeta}}(1+e_m(\xi))\Phi_{\xi,\zeta-2\xi}\right]\\
 &\quad+\sum_{\xi,\zeta}\Re\!\left[
   \overline{\Phi_{\xi,\zeta}}(1+e_m(\zeta))\Phi_{\xi-2\zeta,\zeta}\right].
\end{align*}

Let $\abs{y}_m$ be the least absolute value of an integer representative
of $y$, and put $\gamma_y=\cos(\pi\abs{y}_m/m)$. Since $\abs{y}_m\le m/2$,
the half-angle identity gives $\abs{1+e_m(y)}=2\gamma_y$.
To bound a product of two Fourier coefficients, assign the smaller weight
to the endpoint nearer zero in the changing coordinate. Set
\[
 \beta(a,b)=
 \begin{cases}
  4/5 & a<b,\\
  1   & a=b,\\
  5/4 & a>b.
 \end{cases}
 \qquad
 2r_1r_2\le\beta(a,b)r_1^2+\beta(b,a)r_2^2 .
\]
Indeed $\beta(b,a)=1/\beta(a,b)$, so the difference is
$(\sqrt{\beta(a,b)}\,r_1-\sqrt{\beta(b,a)}\,r_2)^2$.

In the first sum take $r_1=\abs{\Phi_{\xi,\zeta}}$,
$r_2=\abs{\Phi_{\xi,\zeta-2\xi}}$, $a=\abs{\zeta}_m$ and
$b=\abs{\zeta-2\xi}_m$. The real part is at most $2\gamma_\xi r_1r_2$.
Apply the inequality and reindex the $r_2^2$ term at $\zeta-2\xi$, holding $\xi$
fixed. Its weight at $(\xi,\zeta)$ now involves $\zeta+2\xi$, with the
same $\gamma_\xi$. For the second sum the changed coordinate is $\xi$:
reindexing at $\xi-2\zeta$ leaves $\gamma_\zeta$ fixed and brings in
$\xi+2\zeta$. Thus, writing
\[
 \omega(y,z)=\beta(\abs{y}_m,\abs{y-2z}_m)+\beta(\abs{y}_m,\abs{y+2z}_m),
\]
we obtain
\[
 4N\langle\phi,P_{\rm aff}\phi\rangle\le
 \sum_{\xi,\zeta}\bigl(\gamma_\xi\omega(\zeta,\xi)
       +\gamma_\zeta\omega(\xi,\zeta)\bigr)\abs{\Phi_{\xi,\zeta}}^2 .
\]

Fix a nonzero frequency and write $a=\abs{\xi}_m$, $b=\abs{\zeta}_m$.
Negating either $y$ or $z$ interchanges $\abs{y-2z}_m$ and $\abs{y+2z}_m$
without changing $\abs{y}_m$. Thus $\omega(\xi,\zeta)=\omega(a,b)$
where integers in $\omega$ are read modulo $m$.

First take the open diamond $2(a+b)<m$. If $b=0$, then $a>0$ and both radii equal $a$,
giving $\omega(a,0)=2$. For $b>0$, $a+2b<m$ and both $a+2b$ and
$m-(a+2b)$ exceed $a$. Thus even if $a+2b$ passes $m/2$ the plus sign
contributes $4/5$. For the minus sign there are three cases:
\begin{itemize}
\item If $a<b$, then $2b-a>a$ and $m-(2b-a)>a$, so the minus sign
also contributes $4/5$. This includes $a=0$.
\item If $a=b$, then $a-2b=-a$, giving weight $1$.
\item If $a>b>0$, then $-a<a-2b<a$, giving weight $5/4$.
\end{itemize}
Hence the bounds for $\omega(a,b)$ in the orders $a<b$, $a=b$, $a>b$
are $8/5$, $9/5$, $41/20$, respectively, the last covering $b=0$.
Exchanging $a,b$ adds the two unequal bounds or doubles the equal one.
Since $0\le\gamma_y\le1$, the coefficient is at most
$\max\{8/5+41/20,18/5\}=73/20$.

If $2(a+b)\ge m$, the angles $\theta=\pi a/m$ and $\pi b/m$ lie in
$[0,\pi/2]$ and sum to at least $\pi/2$. Thus
$\gamma_\xi+\gamma_\zeta\le\cos\theta+\sin\theta\le\sqrt 2<17/12$.
Each $\omega$ is at most $5/2$, so the coefficient is at most
$85/24<73/20$, including on the boundary.
Finally $\Phi_{0,0}=0$ by centering. The squared coefficients sum to
$N\norm{\phi}_2^2$, so division by $4N$ gives the asserted one-sided bound.
\end{proof}

\subsection{Unit moves, augmentation and laziness}
On axis $i=1,2$, let $\sigma_i$ add the other coordinate to coordinate $i$
and let $\tau_i$ add one to coordinate $i$. Both leave the other coordinate
fixed. The forward affine moves on this axis are $\sigma_i^2$ and
$\tau_i\sigma_i^2$.

\begin{proof}[Proof of the contraction in Lemma~\ref{lem:walk}]
Fix a centered $\phi$ and write $D(T)=\norm{\phi\circ T-\phi}_2$ for a
permutation $T$. Expanding the square and reindexing gives
\[
 D(T)^2=2\norm{\phi}_2^2-\langle\phi,\phi\circ T\rangle
                           -\langle\phi,\phi\circ T^{-1}\rangle.
\]
Summing over the four forward affine labels gives exactly
$8\langle\phi,(\id-P_{\rm aff})\phi\rangle$, at least
$\tfrac12\norm{\phi}_2^2$ by Lemma~\ref{walk:fourier}.
For permutations $T,T'$, insert $\phi\circ T$ in the difference defining
$D(T'T)$. The triangle inequality and reindexing at $Tx$ give
$D(T'T)\le D(T)+D(T')$. On one axis let $a=D(\sigma_i)$ and $b=D(\tau_i)$. Then
\[
 D(\sigma_i^2)^2+D(\tau_i\sigma_i^2)^2
 \le 4a^2+(2a+b)^2\le 9(a^2+b^2),
\]
where the last slack is $(a-2b)^2+4b^2$. Adding the two axes yields
the unnormalized estimate
\[
 \sum_{i=1}^2\bigl(D(\sigma_i)^2+D(\tau_i)^2\bigr)
 \ge \tfrac1{18}\norm{\phi}_2^2 .
\]

Start with the four unit moves and their inverses. At $x$ add one step
to each distinct other wire sharing an input row with $x$, even if a
square label already reaches it. Multiple common rows give only one
extra step. The number $b_x$ of these neighbors is at most $(k-1)g$:
if any row contains $x$, all the others containing it intersect that row,
so at most $\Delta+1=g$ rows contain $x$. Unused vertices have $b_x=0$.
With $d$ the least power of two at least $2(8+(k-1)g)$, add
$d-8-b_x\ge d/2$ holding labels at $x$. Dividing all multiplicities
by $d$ gives $P$. The inverse labels and the undirected neighbor relation
make $P$ symmetric, and every row and column sums to one. In particular
$P(x,x)\ge1/2$ and $P(x,y)\ge1/d$ whenever $x,y$ belong to the same row,
including $x=y$.

Expand the squared difference using both marginal sums. Each inverse
label contributes the same displacement energy as its forward label,
extra edges contribute nonnegative terms, and loops contribute zero. Thus
\[
 d\langle\phi,(\id-P)\phi\rangle
 =\frac12\sum_{x,y}dP(x,y)(\phi(y)-\phi(x))^2
 \ge \tfrac1{18}\norm{\phi}_2^2\ge 10^{-4}\norm{\phi}_2^2 .
\]
Hence $\langle\phi,P\phi\rangle\le\rho\norm{\phi}_2^2$ with
$\rho=1-10^{-4}/d\in(0,1)$. For any real $\psi$, retaining just the
diagonal in the sum of squares gives
\[
 2\norm{\psi}_2^2+2\langle\psi,P\psi\rangle
 =\sum_{x,y}P(x,y)(\psi(y)+\psi(x))^2
 \ge 4\sum_xP(x,x)\psi(x)^2\ge 2\norm{\psi}_2^2 .
\]
Apply $\langle\psi,P\psi\rangle\ge0$ to $\psi=\rho\phi-P\phi$.
Symmetry gives $\langle\phi,P^2\phi\rangle=\norm{P\phi}_2^2$ and the
column sums ensure that $P\phi$ is centered. We obtain
\[
 2\rho\norm{P\phi}_2^2
 \le\rho^2\langle\phi,P\phi\rangle+\langle P\phi,P^2\phi\rangle
 \le\rho^3\norm{\phi}_2^2+\rho\norm{P\phi}_2^2 .
\]
Subtracting the last term and dividing by $\rho$ gives
$\norm{P\phi}_2\le\rho\norm{\phi}_2$.
\end{proof}

\subsection{Endpoint multiplicities}
Recall $Q=G^{-1}\sum_{\ell=1}^G P^\ell$ and $\mu_x(w)=Q(x,w)$.
Every power of $P$ is symmetric and stochastic, hence so is $Q$.
Number the outgoing steps $1,\ldots,d$ separately at each vertex.
From $x$, choose a length $\ell\in\{1,\ldots,G\}$ and a string of $G$
step numbers uniformly, using only the first $\ell$ steps. Of the
$F=Gd^G$ equally likely choices, the number ending at $w$ is
\[
 F\mu_x(w)=\sum_{\ell=1}^G d^{G-\ell}(dP)^\ell(x,w):
\]
matrix multiplication counts the labeled paths, and the unused labels
give the factor $d^{G-\ell}$. These integers sum to $F$ over $w$ and
also over $x$. Thus a site receives slots from at most $F$ sources.
For two independent choices from the same source, summing over sources
gives the ordered multiplicity
\[
 \sum_x F\mu_x(w)\,F\mu_x(w')=F^2(Q^2)(w,w').
\]
Here we used $Q(x,w)=Q(w,x)$. Thus $(Q^2)(w,w')>0$ exactly when
$w,w'\in\supp\mu_x$ for some $x$, including $w=w'$. For fixed $w$
the integer multiplicities sum to $F^2$ over $w'$, so there are at most
$F^2$ possible partners. The partner specifies the unordered pair incident
to $w$, with a loop counted once.

Dividing by $NF^2$ gives the ordered probability $(Q^2)(w,w')/N$ under
a uniform source. The two orientations have equal mass off the diagonal,
so assigning half the total weight to pairs gives each supported unordered
pair weight $(2-\ind{w=w'})(Q^2)(w,w')/(2N)$.

For the variance estimate keep the endpoints ordered. Let
$B:V^2\to\{0,1\}$ be any indicator, not necessarily symmetric. Conditional
on $x$, draw twice independently from $\mu_x$. The damage probability
and its uniform mean are
\[
 f(x)=\sum_{w,w'}\mu_x(w)\mu_x(w')B(w,w'),\qquad
 q=\E_x f(x)=\frac1N\sum_{w,w'}(Q^2)(w,w')B(w,w').
\]
The mean uses all $N$ sources, including the padding.

\subsection{A common path for all splits of a fixed length}
\begin{proof}[Proof of the variance bound in Lemma~\ref{lem:walk}]
For each $L=2,\ldots,2G$, take a stationary path $X_0,\ldots,X_L$,
with probability $N^{-1}\prod_{i=1}^L P(x_{i-1},x_i)$ for the sequence
$x_0,\ldots,x_L$. Write $\E_L$ for this expectation and
$B_L=B(X_0,X_L)$. At a split $L=\ell+\ell'$ with both lengths in
$\{1,\ldots,G\}$, summing over intermediate vertices gives
\begin{align*}
 \Pr(X_0=w,X_\ell=x,X_L=w')
 &=N^{-1}P^\ell(w,x)P^{\ell'}(x,w')\\
 &=N^{-1}P^\ell(x,w)P^{\ell'}(x,w').
\end{align*}
The second equality reverses only the first segment, using symmetry of
$P^\ell$. The split vertex is uniform for every length pair. Given the
lengths and the split vertex, the endpoints are independent with the two
indicated rows.

Now choose $\ell,\ell'$ independently and uniformly before drawing the path
of length $\ell+\ell'$. Conditioning on $X_\ell=x$ leaves each length pair
with probability $1/G^2$. Averaging the two rows separately therefore
gives the conditional law $\mu_x(w)\mu_x(w')$.

For a fixed $L$ the possible split times are
\[
 I_L=\{\max(1,L-G),\ldots,\min(G,L-1)\},\qquad
 n_L=\abs{I_L}=\min(L-1,2G+1-L).
\]
Each $\ell\in I_L$ fixes $\ell'=L-\ell$. Thus $n_L\ge1$ and
$\sum_L n_L=G^2$: a uniform length pair selects $L$ with probability
$n_L/G^2$, then a uniform split in $I_L$. For every test $\psi:V\to\R$,
the joint law above gives
\begin{equation}\label{walk:split}
 G^2\E_x[f(x)\psi(x)]
 =\sum_{L=2}^{2G}\E_L\!\left[B_L\sum_{\ell\in I_L}\psi(X_\ell)\right].
\end{equation}
For fixed $L$ the path law does not depend on the split. This lets us
sum the tests on one path with one common endpoint indicator $B_L$.

Set $\phi=f-q$, $\sigma^2=\E_x\phi(x)^2=\Var_x f(x)$ and
$Y_L=\sum_{\ell\in I_L}\phi(X_\ell)$. For $0\le i\le j\le L$ the
unobserved suffix sums to one by the row sums and the prefix leaves
$X_i$ uniform by the column sums. The joint mass at $x,y$ is therefore
$N^{-1}P^{j-i}(x,y)$. Interchanging the observations for $i>j$ gives
\[
 \E_L[\phi(X_i)\phi(X_j)]
 =N^{-1}\langle\phi,P^{\abs{i-j}}\phi\rangle
 \le \rho^{\abs{i-j}}\sigma^2 .
\]
Indeed every power preserves centering, so the contraction iterates and
Cauchy--Schwarz gives the bound, with equality at lag zero. For each
fixed split there is one zero lag and at most two other split times at
each positive distance. Expanding the square yields
\[
 \E_L Y_L^2\le n_L\biggl(1+2\sum_{i\ge1}\rho^i\biggr)\sigma^2
 = n_L\frac{1+\rho}{1-\rho}\sigma^2.
\]

For any $\lambda\in\R$, completing a square on this same path gives
\[
 n_L B_L(2\lambda Y_L-n_L\lambda^2)
 =B_L\bigl(Y_L^2-(Y_L-n_L\lambda)^2\bigr)\le Y_L^2.
\]
After expectation and division by $n_L$, the bound per total length
is independent of the number of splits. Use \eqref{walk:split} with
$\psi=2\lambda\phi-\lambda^2$. Since $\E_x[f(x)\phi(x)]=\sigma^2$,
summing over the $2G-1$ lengths gives
\[
 G^2(2\lambda\sigma^2-\lambda^2 q)
 \le 2G\frac{1+\rho}{1-\rho}\sigma^2
 =G C_v\sigma^2,\qquad C_v=\frac{2(1+\rho)}{1-\rho}=40000d-2 .
\]
Take $\lambda=C_v/G>0$. The right side is $G^2\lambda\sigma^2$;
subtracting it and dividing by $G^2\lambda$ gives
$\Var_x f(x)\le C_v q/G$, without dividing by the mean or variance.
\end{proof}
\clearpage
\section{Projectors and the encoded trial state}\label{app:encoding}

A color check may use different sets of roles at two ports of the same row.
For Proposition~\ref{prop:zero} we need a recovery permutation on every
physical word, but agreement of the recoveries only on the encoded state.
Even there it would not suffice to recover each basis bit correctly if the
unused registers retained a record of the bit.

\subsection{Logical coordinates}
For a finite alphabet $X$ use the orthonormal basis $\ket{y}$ of assignments
$y\in X^L$ to a register set $L$. An ordered injection $e$ of ports into $L$
splits a word into $y\circ e$ and its restriction to the complementary registers.
Thus the extension of a local matrix $B$ has entries
\[
  B(y\circ e,y'\circ e)\,\ind{y=y'\ \text{off }\ran e}.
\]
It acts by $B$ on each column of amplitudes obtained by fixing the complement
and any external reference. All changes of word coordinates below are bijections
on the indicated bases, with the corresponding unitary change on vectors and
both indices of matrices. In particular these column identities apply to
entangled states.

In the active case of Section~\ref{sec:block} the scalar rows are zeros. Keep
every positive-arity occurrence, including repetitions and zero matrices. Number
the $a_0$ wires in their declared supports in increasing order and place them at
the first $a_0$ vertices of the square in row-major order. Neither change sorts
the ports within a row. Write $H_{\mathrm{act}}$ for the compressed sum divided
by the original $M$, and $H_\square$ for its extension to the $N$ logical
qubits. Up to register order,
\[
  H=H_{\mathrm{act}}\otimes\id_{n-a_0},\qquad
  H_\square=H_{\mathrm{act}}\otimes\id_{N-a_0},
\]
where the subscripts count idle qubits. Both operators are direct sums of
copies of $H_{\mathrm{act}}$, by the column formula. Their minima agree, and
each kernel is the active kernel tensored with the entire idle space.

If $u=0$, choose values of the idle input bits giving a nonzero column
of a ground vector. Normalize it and append $\ket{0}^{\otimes(N-a_0)}$, obtaining a unit
vector $\varphi$ in $\ker H_\square$. Over the retained rows we have
\[
  \sum_i\norm{h_i\varphi}^2=M\langle\varphi,H_\square\varphi\rangle=0,
\]
so every extended $h_i$ kills $\varphi$.
The wire injections preserve intersections. Coloring each row by the least
color unused by its earlier neighbors works since at most $\Delta$ of the
$g=\Delta+1$ colors are forbidden.

\subsection{Reversible recovery}
Put $\nu=\log_2 F$, an integer since $F=Gd^G$ and $G,d$ are powers of two.
Use binary polynomial masks (bit $b$ is the coefficient of $X^b$) modulo the
least monic irreducible mask of degree $\nu$. To see that such a mask exists,
split $X^{2^\nu}-X$ over $\F_2$, adjoining roots of irreducible factors as
needed. The derivative is $-1$, so there are $2^\nu$ distinct roots. They
form a field: raising to $2^\nu$ preserves sums and products in characteristic
two, and fixes the inverse of each nonzero root. An element of degree $e$
over $\F_2$ generates a field of $2^e$ elements and satisfies $X^{2^e}=X$,
since the multiplicative group has order $2^e-1$. Thus at most
$\sum_{e=1}^{\nu-1}2^e<2^\nu$ roots have degree less than $\nu$. A remaining
root has degree $\nu$ by the dimension of the field. Its minimal polynomial
suffices.

In $\F$ take $z_\ell$ to have mask $\ell-1$ for $1\le\ell\le R$; these
are distinct since $R=2G-1\le F$. The qubit inclusion $\iota$ uses masks
$0,1$. We adapt the polynomial sharing of Cleve, Gottesman and
Lo~\cite[Theorem~5]{cgl} from a prime field to this binary extension.
For $\xi\in\F$ and $b\in\F^{G-1}$ set
\[
  f_{\xi,b}(X)=\xi X^{G-1}+\sum_{j=0}^{G-2} b_jX^j,\qquad
  E\ket{\xi}=F^{-(G-1)/2}\sum_b
       \ket{(f_{\xi,b}(z_\ell))_{\ell=1}^R}.
\]
Thus $\xi$ specifies the degree-$(G-1)$ coefficient, not the constant term.

For any $G$ roles $T$, interpolate the received values by a polynomial $f$ of
degree less than $G$. Output the coefficient of $X^{G-1}$ and the evaluations
of $f$ on $T^c$, in role order. Call this change of coordinates $U_T$.
The latter evaluations are computed from $T$, not read from $T^c$.

\begin{lemma}\label{encoding:recovery}
The map $U_T$ is a basis permutation and $E$ is an isometry. With the actual
omitted shares left untouched,
\[
 (U_T\otimes\id)E\ket{\xi}=\ket{\xi}\otimes\Omega_T,\qquad
 \Omega_T=F^{-(G-1)/2}\sum_{y\in\F^{T^c}}\ket{y}\otimes\ket{y}.
\]
\end{lemma}

\begin{proof}
Evaluation in degree less than $G$ on $G$ distinct points is injective:
the difference of two fits is divisible by all $G$ distinct linear factors.
It is bijective since both sets have size $F^G$. At fixed $\xi$, evaluation
on the $G-1$ omitted points is also bijective in $b$: subtract the prescribed
term $\xi X^{G-1}$ and interpolate
in degree less than $G-1$. This gives the inverse of $U_T$ on every output:
recover $b$ and evaluate on $T$. In the encoded sum, change variables from $b$
to those omitted values. The computed and actual strings then both equal $y$,
giving the formula. Its right sides are orthonormal as $\xi$ varies. Since the
same unit vector $\Omega_T$ occurs for every $\xi$, the identity extends by
linearity with arbitrary reference vectors in place of scalar coefficients.
\end{proof}

\subsection{The physical checks}
Write $n_{xw}=F\mu_x(w)$. The symmetric stochastic walk has $dP$ integral,
so
\[
   FQ=\sum_{\ell=1}^G d^{G-\ell}(dP)^\ell
\]
is integral with row and column sums $F$. Thus each source $x$ has $F$ slots
per role and each site $w$ holds $F$ slots per role. At $w$ list packets by
role, then source in row-major order, then offset $0\le b<n_{xw}$. Inside
a packet the low base-$F$ digits are its $F$ payload symbols in increasing
mask order of the address $h\in\F$, and the high digit is its label. The first
packet is least significant. The site dimension is $F^{RF(F+1)}$.
Regrouping slots by
\[
     (w,\ell,x,b)\longleftrightarrow(x,\ell,w,b)
\]
moves each whole packet. Restricting to any site set on either side keeps
exactly the slots with $w$ in that set, so local regrouping followed by identity
extension agrees with global regrouping, even on words with collisions.

For a tested site set $S$, let $L$ be the slots of one $(x,\ell)$ in $S$.
Let $D_L$ be the diagonal indicator of distinct labels there. Use the pass
\[
  B_L=D_L\,\frac{1}{|L|!}\sum_{\pi\in\operatorname{Sym}(L)} U_\pi,
  \qquad U_\pi\ket{y}=\ket{y\circ\pi^{-1}},
\]
where $y$ lists whole packets. Inversion makes the average self-adjoint and
left multiplication by any permutation fixes it, hence it is idempotent.
Label injectivity is permutation invariant, so $D_L$ commutes with the average
and $B_L$ is an orthogonal projector, the identity for zero or one slot.
The symmetry reject is $\id-\bigotimes_{x,\ell} B_{L(x,\ell,S)}$. Tag $0$
takes $S=\{w\}$; a pair takes $S=\{w,w'\}$ in increasing site order. This
permits exchanges across endpoints. A loop uses the site once and has the
same matrix as tag $0$, but is a separate occurrence.

For a color $c$ at $w$, separate all local labels from all payloads. The
reject is block diagonal in the label word $\lambda$. If any $(x,\ell)$
has a repeated label at $w$, the block is $\id$, even for an unused color.
Otherwise consider every occurrence $i$ of color $c$ and every common seed
$\alpha=(a,h)\in\F^2$. At each ordered port $x$ of $S_i$ list the roles
where label $a+z_\ell h$ occurs in that source and role at $w$. If any list
has length less than $G$, skip this entire $(i,\alpha)$, giving it identity
pass. Otherwise take the first $G$ roles in increasing order at each port,
denoted $T_x$, and read position $h$ in each uniquely matching packet.

Let $U$ regroup these selected registers by port and apply $U_{T_x}$ at
each, putting the recovered symbols first in port order. Keep the computed
strings and all unused payloads as spectators. With $\iota_i$ the tensor of
qubit inclusions on these ports, the active reject is
\[
  C_{i,\alpha}=U^*(\widehat h_i\otimes\id)U,\qquad
  \widehat h_i=\id-\iota_i(\id-h_i)\iota_i^* .
\]
Here $h_i$ is local. On $\ran\iota_i$ the operator $\widehat h_i$ acts as
$h_i$ in the included basis, and on its orthogonal complement as identity.
Thus $C_{i,\alpha}$ is an orthogonal projector. Any recovered symbol outside
$\{0,1\}$ forces rejection of the whole word, even if $h_i=0$. There is no
comparison with actual omitted shares.

With $\lambda$ fixed, a payload address specifies the source and role, and
its label $\gamma$ and position $h$ determine $(a,h)=(\gamma-z_\ell h,h)$.
Thus distinct seeds never
share a payload register. For equal seeds different rows of this color have
disjoint ports. Within a row the selected registers are distinct by the port
injection and the role order. Consequently the active factors commute, and
the legal block of the color reject is the orthogonal projector
\[
   \id-\prod_{(i,\alpha)\ \text{active of color } c}(\id-C_{i,\alpha}).
\]
Indeed each pass fixes the product, which in turn fixes every vector
passing all factors. The empty product is identity. The direct sum over
legal and illegal blocks is a single one-site projector. The color check
enforces the joint pass of all active factors at the check's full weight.

\subsection{Weights and the common witness}
\begin{proof}[Proof of Proposition~\ref{prop:zero}]
The $NJ$ vertex checks have weight $1/(2NJ)$ each. For $w\le w'$ include
a pair precisely when $(Q^2)(w,w')>0$, with weight
\[
  \frac{(2-\ind{w=w'})(Q^2)(w,w')}{2N}.
\]
By symmetry the two orientations off the diagonal contribute equally.
The total weight of the pair checks is therefore
\[
  \frac{1}{2N}\sum_{w,w'}(Q^2)(w,w')=\frac12,
\]
which equals the weight of the vertex checks.
All weights are positive integer multiples of $1/(2NJF^2)$ since
$F^2Q^2=(FQ)^2$ is integral. Each row of this nonnegative integer matrix
sums to $F^2$, hence has at most $F^2$ positive entries. At site $w$ the
other endpoint of an incident pair indexes such an entry in row $w$ and
determines the pair, even for a loop. This gives incidence at most $J+F^2$
and at most $2(J+F^2)$ other checks meeting any check.

The symmetry checks are added physical occurrences. Skipping a factor removes
no occurrence; a deletion $\D$ in the soundness argument omits named checks
from this fixed list and leaves surviving weights unchanged.

Suppose $u=0$. Start with $\varphi^{\otimes F^2}$, one copy of the
padded state per seed $\alpha\in\F^2$.
Apply $E\iota$ to every qubit. Route role $\ell$ of wire $x$ in copy $(a,h)$
to position $h$ of the table indexed by label $a+z_\ell h$ in block
$(x,\ell)$. The inverse address formula above makes this a permutation of
all share registers.

On the full slot set $L$ of each $(x,\ell)$, place the label-indexed tables
$Y$ coherently:
\[
  \ket{Y}\longmapsto
  \frac{1}{\sqrt{F!}}\sum_{\sigma:L\overset{\sim}{\to}\F}
       \ket{\bigl(\sigma(b),Y(\sigma(b))\bigr)_{b\in L}} .
\]
The labels recover $\sigma$ and then the payloads recover $Y$, so these
columns are orthonormal. Tensor these maps and return to site coordinates,
obtaining a unit vector $\Phi$. Permuting whole packets on any subset extends
by identity to a permutation of the block, merely reindexing the equal
summands. Every subset has distinct labels. Hence all symmetry checks pass.

Fix the other sites and the labels at $w$. If the resulting column is not
identically zero, the full labels specify one bijection per block, independent
of the local payloads, and the sector is legal. For any active $(i,\alpha)$
the selected registers are exactly the indicated shares of the ports of
copy $\alpha$. Fix also the unused local payloads and the computed strings
after $U$. The unused and remote registers fix the actual omitted strings
of these ports and every share of every other qubit, by the inverse address
formula.

More explicitly, bring the qubits in $\{\alpha\}\times S_i$ to the front
in port order. For each remaining qubit $\omega$ let $d_\omega$ be its fixed
word of $R$ shares. Contract on these remaining qubits to obtain
\[
   \theta=\left(\id\otimes\bigotimes_\omega (\bra{d_\omega}E\iota)\right)
             \varphi^{\otimes F^2}.
\]
Then $h_i\theta=0$: the local matrix can act before the contraction, where
its extension annihilates $\varphi$ in copy $\alpha$.
By Lemma~\ref{encoding:recovery} the recovered column is exactly
\[
  (F!)^{-NR/2}
  \left(\prod_{x\in S_i}
     \bra{y_x,y'_x}\Omega_{T_x}\right)\iota_i\theta ,
\]
where $y_x$ is the computed string and $y'_x$ the actual omitted string.
The prefactor comes from the $NR$ fixed placements. Neither the scalar nor
$\theta$ varies with the recovered symbols. Since $\widehat h_i\iota_i
=\iota_i h_i$, the whole column passes. Reassembling the columns gives
acceptance of each active factor, hence of each color check on the same
$\Phi$. Thus $P_r\Phi=0$ for every occurrence of $A=\sum_r w_rP_r$.

Finally pack $t=1+\chi s$ blocks at each site, first block least significant.
Let $W$ unpack and transpose the site and block indices. Writing the left
sides as conjugations of the packed operators, we have on the full space
\[
   W P_r^{[t]}W^*=\id-(\id-P_r)^{\otimes t},\qquad
   W K W^*=\sum_r w_r\bigl[\id-(\id-P_r)^{\otimes t}\bigr].
\]
Indeed restriction to the ordered support commutes with unpacking, and
equality on idle sites is equality there in every block. Thus the complement
of the local tensor pass is an orthogonal projector on the same support.
Each $P_r^{[t]}$ kills $W^*\Phi^{\otimes t}$, so positivity gives $v=0$.
\end{proof}

\subsection{Charging each logical row once per seed}\label{proof:positive}
\begin{proof}[Proof of Theorem~\ref{thm:positive}]
The lower bound is Theorem~\ref{thm:main}. For the upper bound take one
unit ground vector $\varphi$ of the input on the padded square. Dropping
idle qubits and adding padding preserve the minimum: the operator on each
register is the active sum tensored with identity. Put
$p_i=\norm{h_i\varphi}^2$, so $\sum_i p_i=Mu$.
Encode a copy of $\varphi$ at each of the $F^2$ seeds as above. Write
$\Phi$ for this unit vector of one block. It passes every symmetry check
regardless of the $p_i$.

One logical charge must pay for all sites reading the same row and seed.
For row $i$ and seed $\alpha$ let $\Phi_{i,\alpha}$ be the result of the
same encoding after replacing just copy $\alpha$ by $h_i\varphi$.
Isometry gives $\norm{\Phi_{i,\alpha}}^2=p_i$. Fix the complete placement
of labels. The color checks preserve this sector, so their costs add over
sectors without cross terms. No conditioning of the symmetry checks is
needed. For every active pair $(i,\alpha)$, applying its reject to the
sector of $\Phi$ gives the corresponding sector of $\Phi_{i,\alpha}$.
Indeed the column formula above now has $\iota_i h_i\theta$ in place of
$\iota_i\theta$: the spectator contraction commutes with the logical
test and $\widehat h_i\iota_i=\iota_i h_i$. The recovered garbage is
unchanged. This argument also applies when that sector has zero mass.

At a fixed placement, a row and seed are active at \emph{at most one}
site. Choose any one port of the row. In each role its requested packet
has just one destination. Two different sites would need $2G$ roles
between them, out of only $2G-1$. The row also has only one color.
The simultaneous reject in a color check is bounded by the sum of its
commuting factors' rejects. Thus if $z_{wc}$ is the cost of color $c$ at
site $w$ in state $\Phi$, summing first within each sector and then over
the orthogonal sectors gives
\[
  \sum_{w,c} z_{wc}\le
  \sum_{i,\alpha}\norm{\Phi_{i,\alpha}}^2=F^2Mu .
\]
No independence between activations is required.

Use $t$ identical blocks in product and regroup by site. Each color
occurrence still has weight $1/(2NJ)$ and costs
$1-(1-z_{wc})^t\le t z_{wc}$. Consequently
\[
      v\le\frac{tF^2M}{2NJ}\,u\le\frac{tF^2}{2}\,u .
\]
Indeed, every row has a port and each wire belongs to at most $g$ rows,
so $M\le\sum_i |S_i|\le gN$ and $g<J$.
\end{proof}

\subsection{Why nonempty supports matter}
A single scalar identity among $M-1$ scalar zeros has $u=1/M$.
The scalar shortcut of \S\ref{sec:walk} gives $v=1$, ruling out a
uniform upper multiplier for that shortcut. Reserve $M$ new qubits.
Give scalar row $i$, even a zero, its own port $n+i$ and the same scalar
times the unary identity. Unused new qubits are idle. Tag scalar words
and original positive-arity words separately. The sum is extended by
identity with the same $M$, and the overlap graph is unchanged.
This takes a scan of the list and $O(\log(n+M))$ bits per new wire name.
The site bound is now $4(n+M)$, not necessarily $4n$.
The two-sided comparison uses the unchanged energy density. When applying
the threshold calculation keep the original $n$ in $a,b$.
\section{Surviving sites and whole-packet symmetry}\label{app:damage}

\subsection{A common site for a light row}
The component kept for a source $x$ must work in every row containing $x$. Its large mass
under $\mu_x$ alone does not give a common site: the other sources in the row use different
measures. We will compare all these measures with the same part of the walk law.

\begin{proof}[Proof of Lemma~\ref{lem:meeting}]
Fix the deleted occurrences $\D$, of original weight $\delta$. Mark $w$ if any of its $J$
vertex checks was deleted, including tag zero. Let $B(w,w')$ be the event that either
endpoint is marked or that the unordered pair check was deleted. The last condition is
false for unsupported pairs. With $x$ uniform on all $N$ sources, including padding, draw
$w,w'$ independently from $\mu_x$. The joint endpoint law is
\[
  \frac1N\sum_{x\in V} Q(x,w)Q(x,w')=\frac{(Q^2)(w,w')}{N},
\]
since $Q$ is symmetric. Thus $f(x)=\Pr[B(w,w')\mid x]$ has mean $q$, the probability of
$B$ under this ordered law. Both endpoint marginals are uniform.

For each deleted pair the combined mass of its orientations is
$(2-\ind{w=w'})(Q^2)(w,w')/N$, twice its weight even for a loop. Hence pair deletions
contribute at most $2\delta$. Each marked site has a distinct deleted witness of weight
$1/(2NJ)$, so there are at most $2NJ\delta$ marked sites. Each marginal assigns them
mass at most $2J\delta$. Taking the union gives
\[
  q\le (2+4J)\delta=C_0\delta.
\]
For $\delta\le\delta_0=\eta/(2C_0)$ we have $q\le\eta/2$. Apply Lemma~\ref{lem:walk} to
the indicator of $B$. Here $\rho=1-10^{-4}/d$, so $2(1+\rho)/(1-\rho)=40000d-2=C_v$.
Every heavy source has $f(x)>\eta=1/(4kd)$ and contributes at least $(\eta/2)^2$ to the
sum of squared deviations. Consequently
\[
  \frac{\abs{\{x\in V:f(x)>\eta\}}}{N}
  \le \frac{4\Var f}{\eta^2}\le \frac{4C_v q}{\eta^2 G}.
\]
Only this counting step needs the bound on $\delta$.

For each $x$, take the graph on the unmarked sites of $\supp\mu_x$ joining distinct
$w,w'$ when $B(w,w')$ is false. Indeed, any two support sites have a pair check, since
$(Q^2)(w,w')\ge Q(w,x)Q(x,w')=\mu_x(w)\mu_x(w')>0$. An isolated site is a component
even if its loop check was deleted. Choose $M_x$ of maximum $\mu_x$-mass, breaking ties
once per source, and set $M_x=\varnothing$ if there is no vertex. An undamaged pair
of draws lies in one component, though the converse can fail if a deleted link has a
surviving detour. By independence given $x$, summing over the disjoint components $C$ gives
\[
  1-f(x)\le\sum_C\mu_x(C)^2
  \le \mu_x(M_x)\sum_C\mu_x(C)\le \mu_x(M_x).
\]
With no vertices the sum is zero and $f(x)=1$. In each role the number of retained slots
is $F\mu_x(M_x)$, between $F(1-f(x))$ and $F$, since site $w$ contributes exactly
$F\mu_x(w)$ slots if retained. A light source has $f(x)\le\eta\le 1/4$, so its component
is nonempty.

Now fix a nonempty row $i$ with all its sources light. Choose $y\in S_i$. For every
$x\in S_i$ we have $P(x,y)\ge 1/d$: distinct ports are joined by a co-support edge, and
$P(y,y)\ge 1/2$ covers $x=y$, including a unary row. Keep the first step to $y$ with
mass $1/d$, followed by any of the positive lengths $1,\ldots,G-1$. This gives the
common submeasure
\[
  \nu(w)=\frac1{dG}\sum_{b=1}^{G-1} P^b(y,w)
  \le \frac1G\sum_{b=1}^{G-1} P^{b+1}(x,w)\le\mu_x(w),
\]
where the first inequality retains just the intermediate site $y$ in the matrix product.
Summing the stochastic rows gives $\nu(V)=(G-1)/(dG)\ge 1/(2d)$ since $G\ge 2$. Thus
\[
  \nu\Bigl(\bigcap_{x\in S_i}M_x\Bigr)
  \ge \nu(V)-\sum_{x\in S_i}\mu_x(V\setminus M_x)
  \ge \frac1{2d}-k\eta=\frac1{4d}>0.
\]
Choose $w_i$ there before examining any state or labels. It has a slot in every required
role of each source, and is unmarked, so in particular the color reject $R_i$ survives.
Scalar rows on this branch are zero, so only nonempty rows need meeting sites.
\end{proof}

\subsection{From checked exchanges to the row projection}\label{proof:projection}
Fix a nonempty all-light row $i$. For $x\in S_i$ let $\mathcal E(x)$ consist of the tag-zero
checks at $w\in M_x$ and every undamaged unordered pair check with both endpoints in
$M_x$, including surviving loops. For a one-block vector $\psi$ with arbitrary reference, set
\[
  \mathcal E_i=\bigcup_{x\in S_i}\mathcal E(x),
  \qquad e_i=\sum_{r\in\mathcal E_i}\norm{P_r\psi}^2.
\]
Both endpoints of a pair must belong to one and the same $M_x$. This is an unweighted
sum over surviving physical occurrences, with no multiplicity for roles or sources. A
loop and the vertex symmetry check are separate occurrences even though their operators
agree. Color checks are not included.

\begin{proof}[Proof of Lemma~\ref{lem:projection}]
Fix one source $x\in S_i$ and role $\ell$. Regroup the physical tensor factors to expose
its $b=F\mu_x(M_x)$ retained slots. This is a permutation of registers: the other slots
of this role, all other blocks and any purifying reference remain present. Write $U_\sigma$
for the unitary moving the packet at slot $a$ to $\sigma(a)$, label and entire payload
together, and $E_{ac}$ for the diagonal projection onto equality of the labels at $a,c$,
regardless of payload. Both act as the identity on the remaining registers.

Join different slots at the same site, and join all slots across each undamaged link of
$M_x$. This graph is connected: lift a site path by choosing a slot at each intermediate
site, possible since $F\mu_x(w)$ is a positive integer there. At a single site use the
vertex symmetry check, even if the loop is lost. Across distinct sites use the pair
check. In either case the check $r$ for an edge $ac$ belongs to $\mathcal E(x)$. Its
accepting factor for this block imposes invariance under all permutations of the slots
on the union of the endpoint sites and distinct labels there. With the other coordinates
fixed, the swap of $a,c$ is one such permutation and equal labels there are excluded.
Thus $\id-U_{(a\,c)}$ and $E_{ac}$ both annihilate $(\id-P_r)\psi$. Their operator norms
are at most $2$ and $1$ by unitarity of the swap and contractivity of the projection. Hence
\[
  \norm{(\id-U_{(a\,c)})\psi}^2\le 4\norm{P_r\psi}^2\le 4e_i,
  \qquad \norm{E_{ac}\psi}^2\le \norm{P_r\psi}^2\le e_i.
\]

For $b\le 1$ the symmetry and distinctness conditions are vacuous. Suppose $b\ge 2$.
Take a simple path of length $h$ between distinct slots, with successive edge swaps
$\tau_1,\ldots,\tau_h$. The word
\[
  (\tau_1\cdots\tau_{h-1})\,\tau_h\,(\tau_1\cdots\tau_{h-1})^{-1}
\]
exchanges just the endpoints: the conjugating permutation sends the penultimate slot to
the first and fixes the last. This uses $2h-1\le 2b$ edge swaps since $h\le b-1$. Any
permutation is a product of at most $b$ transpositions: composing on the left with the
swap of a moved slot and its image fixes that slot without disturbing any fixed slot.
Thus at most $2b^2$ edge swaps suffice, with the empty word for the identity.
For unitaries $U,W$,
\[
  \norm{(\id-UW)\psi}\le \norm{(\id-U)\psi}+\norm{U(\id-W)\psi}
  =\norm{(\id-U)\psi}+\norm{(\id-W)\psi}.
\]
Each term therefore uses the original vector, not a state after preceding exchanges.
Adding norms before squaring yields
\[
  \norm{(\id-U_\sigma)\psi}^2\le (2b^2\cdot 2\sqrt{e_i})^2=16b^4e_i.
\]
Let $T$ average $U_\sigma$ uniformly over all permutations of the $b$ slots. Inversion
preserves the average, so $T^*=T$. Left multiplication permutes its summands, so
$U_\sigma T=T$ for every $\sigma$. Thus $T$ maps into the invariant space, on which it
acts as the identity, and is its orthogonal projection. The triangle inequality gives
\[
  \norm{(\id-T)\psi}\le\frac1{b!}\sum_\sigma\norm{(\id-U_\sigma)\psi}
  \le 4b^2\sqrt{e_i}.
\]

For any $a\ne c$ choose $\sigma$ carrying them to an edge $a'c'$: fix $a$ and interchange
$c$ with the first neighbor on a path from $a$ to $c$, doing nothing if already adjacent.
Moving the packets moves the equality event: $U_\sigma E_{ac}=E_{a'c'}U_\sigma$.
Write $U_\sigma\psi=\psi+(U_\sigma-\id)\psi$ and use contractivity to obtain
\begin{align*}
  \norm{E_{ac}\psi}^2
    &=\norm{E_{a'c'}U_\sigma\psi}^2\\
    &\le 2\norm{E_{a'c'}\psi}^2+2\norm{(U_\sigma-\id)\psi}^2
     \le 2(e_i+16b^4e_i).
\end{align*}
Let $D$ project onto distinct labels in this block. Each basis word violating this
condition has an equal-label pair, so $\id-D\le\sum_{a\ne c}E_{ac}$, with at most
$b^2$ summands. Distinctness is permutation invariant, hence $D$ commutes with $T$
and the block pass projector is $\Pi_{x,\ell}=DT$. The summands in
$\id-DT=(\id-D)+D(\id-T)$ have orthogonal ranges. Consequently
\begin{align*}
  \norm{(\id-\Pi_{x,\ell})\psi}^2
    &\le \norm{(\id-D)\psi}^2+\norm{(\id-T)\psi}^2\\
    &\le 2b^2(e_i+16b^4e_i)+16b^4e_i\le 100F^6e_i,
\end{align*}
since $2b^2+32b^6+16b^4\le 50F^6$ for $1\le b\le F$. For zero or one slot the loss
is zero without any edge estimate.

The factors of $\Pi_i=\prod_{x\in S_i}\prod_{\ell=1}^R\Pi_{x,\ell}$ act on disjoint
registers. In a joint eigenbasis a product fails only if some factor fails. Thus
\[
  L_i=\norm{(\id-\Pi_i)\psi}^2
  \le\sum_{x\in S_i}\sum_{\ell=1}^R\norm{(\id-\Pi_{x,\ell})\psi}^2
  \le 100kRF^6e_i.\qedhere
\]
\end{proof}
\section{One decoded state off the code}\label{app:readout}

For $G=2$, put $0,0,z_3-z_1$ in the three requested registers of one wire.
Interpolation on roles $1,2$ gives slope $0$; on roles $1,3$ it gives slope $1$.
Both are valid qubit symbols. To prove Lemma~\ref{lem:readout} we fix a decoder
before choosing a row to test. We then count placements on which the site test uses
exactly the decoder's registers. We need agreement only on those placements.

\subsection{The joint channel}
Fix $\D$ with $\delta\le\delta_0$ and a unit vector $\psi$ on one physical block
and an arbitrary reference. Regroup the packets by source, a permutation of tensor
factors. For each light source $x$, choose the maximum-mass component $M_x$ once,
breaking ties independently of the state and of the row. Retain all slots of $x$ at
sites in $M_x$ in every role. The set $\Omega_x$ of retained slots (site and offset)
is the same in each role. An undamaged pair of independent $\mu_x$-draws lies in a
single surviving component. Thus $1-f(x)\le\sum_C\mu_x(C)^2\le\mu_x(M_x)$,
where the component masses sum to at most one. The size $n_x$ of $\Omega_x$ satisfies
\[
  F(1-f(x))\le n_x=\sum_{w\in M_x}F\mu_x(w)\le F.
\]
Let $\Pi_x$ be the product over roles of the projections onto permutation symmetry
of whole packets and distinct labels in these slots, as in Lemma~\ref{lem:projection}.
It acts trivially on the other slots. For a heavy source put $\Pi_x=0$.

Choose one uniform seed $\alpha=(a,h)\in\F^2$, independent of the state, for all
sources. We describe the readout $U_{x,\alpha}$ following a pass of $\Pi_x$. It
suffices to define it on the span of words with distinct labels within each retained
role. On such a basis word write $\Lambda_{x\ell}$ for the set of retained labels
in role $\ell$ and $\pi_{x\ell}:\Omega_x\to\Lambda_{x\ell}$ for the bijection giving
the label in each slot. Sort the payloads by label: for $b,c\in\F$ the table entry
at $(\ell,c,b)$ is register $b$ of the packet in slot $\pi_{x\ell}^{-1}(c)$, or zero if
$c\notin\Lambda_{x\ell}$. Keep the sets, the placements $\pi_{x\ell}$ and every
packet outside the retained slots in the reference. This change of coordinates is
reversible: the placement tells where to put each labeled payload back.

List in increasing order the roles $\ell$ for which
$\lambda_\ell=a+z_\ell h\in\Lambda_{x\ell}$. If there are fewer than $G$, return
$\ket{0}$ and keep the whole table with a shortage tag. Otherwise use the first $G$
roles in the list, denoted by $T_x$, and take just the entries
$(\ell,\lambda_\ell,h)$ for $\ell\in T_x$. None is padding. Apply the recovery
permutation of Appendix~\ref{app:encoding}: interpolate the polynomial of degree
below $G$ on those nodes and output its coefficient $y$ of degree $G-1$ and its
evaluations on the other $G-1$ nodes. These latter values are computed, not read.
Keep them and all untouched table entries in the reference. Replace $y$ by a qubit
and a tag via
\[
 Z\ket{y}=\begin{cases}
  \ket{y}\ket{*},& y\in\{0,1\},\\
  \ket{0}\ket{y},& y\notin\{0,1\}.
 \end{cases}
\]
The tag $*$ is common to both bits and orthogonal to every invalid tag. The reset
therefore makes no copy of a valid bit. The shortage and recovery records are
orthogonal. In the recovery case the qubit and tag determine $y$, so we can invert
the recovery permutation, then undo sorting. In the shortage case we undo sorting
directly. This proves that $U_{x,\alpha}$ is an isometry for arbitrary payloads.

With separate orthogonal records for failure and pass, the full wire map is
\[
 D_{x,\alpha}\xi=
   \ket{\mathrm{fail}}\otimes\ket{0}\otimes(\id-\Pi_x)\xi
   +\ket{\mathrm{pass}}\otimes U_{x,\alpha}\Pi_x\xi .
\]
The last term is absent on a heavy wire. The failure record retains the entire
failed input, and the two terms have squared norms summing to $\norm{\xi}^2$.
Hence $D_\alpha=\bigotimes_x D_{x,\alpha}$ is an isometry. With the original
reference and all new records included in the partial trace, set
\[
 \rho_{\rm dec}=\frac{1}{F^2}\sum_{\alpha\in\F^2}
   \tr_{\rm ref}\bigl(D_\alpha\ket{\psi}\bra{\psi}D_\alpha^*\bigr).
\]
Equivalently, attach the orthogonal seed records $\ket{\alpha}$ with amplitudes
$1/F$ and trace them out too. The resulting state on the padded logical register
has trace one. We may trace out padding and restore idle input qubits in state
$\ket{0}$ without changing any retained row expectation.

\subsection{Failures on the tested wires}
Fix an all-light logical row $i$. Use its given port order in every tensor product
on $S_i$ and extend operators by the identity on spectators. For a fixed seed,
$\norm{h_i D_\alpha\psi}^2$ is unchanged if we omit every $D_{x,\alpha}$ with
$x\notin S_i$: in the squared norm these factors give $D_{x,\alpha}^*D_{x,\alpha}
=\id$. We therefore leave those entire sources in the reference.

Write $\Pi_i=\prod_{x\in S_i}\Pi_x$, $\phi=\Pi_i\psi$ and
$U_\alpha=\bigotimes_{x\in S_i}U_{x,\alpha}$. The branch with pass tags on these
wires has vector $U_\alpha\phi$ apart from the tags. All other branches together
have mass $1-\norm{\phi}^2=L_i$. Let $\mathsf A_\alpha$ be the diagonal projection
onto words with distinct retained labels in each row block and at least $G$
available roles at every port. On $\phi$, this event is determined by the recorded
sets $\Lambda=(\Lambda_{x\ell})_{x\in S_i,\,1\le\ell\le R}$. Since $h_i$ acts
only on the qubits, different sets and different branch tags remain orthogonal after
it acts. Charging failures and shortages at their full mass gives
\begin{equation}\label{readout:split}
 \norm{h_i D_\alpha\psi}^2\le L_i+\norm{(\id-\mathsf A_\alpha)\phi}^2
                         +\norm{h_i U_\alpha\mathsf A_\alpha\phi}^2 .
\end{equation}

To bound shortages, fix $\Lambda$ first. Each set $\Lambda_{x\ell}$ has size $n_x$.
For distinct roles $\ell,\ell'$, prescribing their requested labels $c,c'$ uniquely
specifies the seed, since their slopes differ:
\[
 h=\frac{c'-c}{z_{\ell'}-z_\ell},\qquad a=c-z_\ell h .
\]
Thus each pair of requests is uniform on $\F^2$. For a fixed $x$, the indicators
of $\lambda_\ell\notin\Lambda_{x\ell}$ are pairwise independent, each of mean
$p_x=1-n_x/F\le f(x)$. Their sum $Y_x$ satisfies
\[
 \Var(Y_x)=(2G-1)p_x(1-p_x)\le\E Y_x\le (2G-1)f(x)\le G/2,
\]
since $f(x)\le\eta\le1/4$. A shortage means at least $G$ misses among $2G-1$
roles. On this event $(Y_x-\E Y_x)^2\ge G^2/4$, so its probability is at most
$4(2G-1)f(x)/G^2\le8f(x)/G$. Take a union bound, not a product, over the ports.

\Needspace{7\baselineskip}
Writing $\phi_\Lambda$ for the part of $\phi$ with sets $\Lambda$, we obtain
\begin{equation}\label{readout:missing}
 \E_\alpha\norm{(\id-\mathsf A_\alpha)\phi}^2
 =\sum_\Lambda\norm{\phi_\Lambda}^2
   \Pr_\alpha[\text{shortage at some port for }\Lambda]
 \le\frac8G\sum_{x\in S_i} f(x).
\end{equation}
Here the weights are independent of the seed and sum to $\norm{\phi}^2\le1$.

\subsection{Rejection under designated-slot exposure}\label{app:slots}
By Lemma~\ref{lem:meeting}, choose $w_i\in\bigcap_{x\in S_i}M_x$ with surviving
color reject $R_i$. For each $x\in S_i$, designate the first slot $\tau_x$ of $x$
at $w_i$ in every role; it exists since $F\mu_x(w_i)>0$. These choices depend
neither on the seed nor on the state. Let $\mathsf X_\alpha$ restrict
$\mathsf A_\alpha$ further by requiring
\[
 \pi_{x\ell}(\tau_x)=\lambda_\ell
 \qquad(x\in S_i,\ \ell\in T_x).
\]
Thus $\mathsf X_\alpha$ selects designated-slot exposure, which implies
site exposure (\S\ref{sec:example}). The remaining packets can occupy any
free slots in their respective blocks.

\begin{lemma}\label{readout:count}
For each seed the rejected masses satisfy
\[
 \norm{h_i U_\alpha\mathsf A_\alpha\phi}^2
  =\Bigl(\prod_{x\in S_i}n_x^G\Bigr)\norm{h_i U_\alpha\mathsf X_\alpha\phi}^2 .
\]
\end{lemma}

\begin{proof}
Fix the sets $\Lambda$ again. In sorted coordinates, two placements with the same
payload table differ by permutations of whole packets within the retained blocks:
in each block move the packet of label $c$ from its old slot to its new slot.
These permutations act independently on disjoint blocks. Since $\Pi_i\phi=\phi$,
the two amplitudes are equal for every fixed sorted table and every fixed value of
all spectator and reference coordinates. Thus, with the fixed sets suppressed,
$\phi_\Lambda$ in sorted coordinates is
\[
 \left(\frac{1}{\sqrt{\abs{\mathcal P_\Lambda}}}
   \sum_{\pi\in\mathcal P_\Lambda}\ket{\pi}\right)\otimes\xi_\Lambda,
 \qquad \abs{\mathcal P_\Lambda}=\prod_{x\in S_i}(n_x!)^R,
\]
where $\mathcal P_\Lambda$ is the product of the sets of block bijections.
The vector $\xi_\Lambda$ contains the joint sorted payload and all spectators;
it can be entangled or zero. The normalization here counts placements only.

In an available sector the $G$ chosen roles at each port are fixed by the sets and
seed. Requiring the designated slot leaves $(n_x-1)!$ of the $n_x!$
placements in each selected block. All other blocks are unrestricted.
The operations after sorting, including $h_i$, leave the placement factor
alone. Hence $\mathsf X_\alpha$ retains the fraction
$\prod_{x\in S_i}n_x^{-G}$ of the \emph{rejected} squared norm. In a sector with
a shortage both sides vanish. The sets remain in the reference, so the identities
add over $\Lambda$.
\end{proof}

\subsection{Matching the recovered registers}
First compare the validity test with the reset. Let $\iota$ include the row of
qubits into the field registers in port order and let $Z_i$ be the tensor product
of the symbol maps $Z$. In recovered coordinates the physical row reject is
\[
 B_i=\id-\iota(\id-h_i)\iota^*
     =(\id-\iota\iota^*)+\iota h_i\iota^* .
\]
The first term rejects the entire subspace with at least one invalid symbol.
On the valid subspace $Z_i\iota\xi=\xi\otimes\ket{*}^{\otimes\abs{S_i}}$ for
\emph{every} qubit vector $\xi$. Thus $h_i Z_i\iota(\id-h_i)=0$, giving
\[
 h_i Z_i=h_i Z_i B_i,\qquad \norm{h_i Z_i\zeta}^2\le\norm{B_i\zeta}^2 .
\]
The inequality uses only that $Z_i$ is isometric and $h_i$ is a projection. Both
relations hold with an arbitrary reference, even for superpositions across the
validity boundary.

\begin{lemma}\label{readout:match}
For each seed the exposed readout satisfies the operator identity
\[
 h_i U_\alpha\mathsf X_\alpha=h_i U_\alpha\mathsf X_\alpha R_i .
\]
\end{lemma}

\begin{proof}
Fix a basis word outside $w_i$, the old reference coordinate and the entire label
array at $w_i$. Only the site payloads vary. The color check preserves this slice,
and $\mathsf X_\alpha$ either keeps it all or kills it all, since the fixed data
determine every placement. If any site block has a repeated label, even on a wire
outside $S_i$, then $R_i$ is the identity here. It remains to consider a kept slice
with legal site labels.

At each port $x$, all slots at $w_i$ were retained, so the local role list
is a subsequence of the component list. On $\mathsf X_\alpha$ it contains
the first $G$ roles $T_x$ of that list. The site test for $(i,\alpha)$ is
therefore active and selects exactly $T_x$. In each selected role $\ell$,
the unique packet with label $\lambda_\ell$ occupies slot $\tau_x$.
Position $h$ of this packet is entry $(\ell,\lambda_\ell,h)$ of the sorted table.

Write $W$ for the site's recovery permutation for this copy. Its outputs are a
row of field symbols and a record $\gamma$ of the computed complementary
evaluations and every unused site payload register. Suppressing the fixed slice
coordinates and reordering reference factors, we claim that for every field row
$\mathbf y$,
\[
 U_\alpha W^*\bigl(\ket{\mathbf y}\otimes\ket{\gamma}\bigr)
   = Z_i\ket{\mathbf y}\otimes\ket{r(\gamma)}
\]
for a record $r(\gamma)$ independent of $\mathbf y$. Indeed, both recoveries have
the same inputs, so they compute the same complementary evaluations. Sorting sends
the selected addresses bijectively to the selected table entries. Each unused entry
is therefore padding, a fixed off-site register, or an unused site register in
$\gamma$. This accounts even for the other positions of each selected packet.
All discarded slots of the tested wires are off site. Unobserved wires, left in
the reference, have all their site payloads in $\gamma$. These data determine every
record apart from the validity tags already included in $Z_i$.

On this slice $\id-R_i$ is the product of the commuting active passes of the
color, including $W^*(\id-B_i)W$ for $(i,\alpha)$, by Section~\ref{sec:block}.
For any vector $\zeta$ in the slice, write
\[
 W(\id-R_i)\zeta=\sum_\gamma \zeta_\gamma\otimes\ket{\gamma}.
\]
The indicated pass factor gives $B_i\zeta_\gamma=0$ for every $\gamma$. Hence
$h_iZ_i\zeta_\gamma=0$ by the reset identity. Applying the claimed formula term by
term gives $h_i U_\alpha\mathsf X_\alpha(\id-R_i)\zeta=0$. This cancellation holds
on each slice, hence on their coherent sum.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:readout}]
Lemma~\ref{readout:match} inserts the color reject before the placement restriction:
\[
 \norm{h_i U_\alpha\mathsf X_\alpha\phi}^2
 =\norm{h_i U_\alpha\mathsf X_\alpha R_i\phi}^2\le\norm{R_i\phi}^2,
\]
since each remaining map is contractive. Lemma~\ref{readout:count} multiplies this
bound by at most $F^{kG}$, since $n_x\le F$ and $\abs{S_i}\le k$. Average
\eqref{readout:split} over the common seed and use \eqref{readout:missing}.
The same site and projected vector work for every seed, so
\[
 \tr(h_i\rho_{\rm dec})\le \frac8G\sum_{x\in S_i}f(x)+L_i
                         +F^{kG}\norm{R_i\Pi_i\psi}^2 .
\]
Expand $R_i\Pi_i\psi=R_i\psi-R_i(\id-\Pi_i)\psi$ in this order.
By the squared triangle inequality and contractivity of $R_i$, the last
squared norm is at most $2\norm{R_i\psi}^2+2L_i$. Substitution gives
\[
 \tr(h_i\rho_{\rm dec})\le \frac8G\sum_{x\in S_i}f(x)
     +2F^{kG}\norm{R_i\psi}^2+(1+2F^{kG})L_i .\qedhere
\]
\end{proof}
\section{Summing the losses and choosing the gain}\label{app:accounting}

\begin{proof}[Proof of Lemma~\ref{lem:deletion}]
Discard the scalar zeros and move the active qubits to the front,
preserving port order within each row. Replacing idle qubits by padding
preserves the raw minimum $Mu$ since tensoring with identity only
repeats eigenvalues.

Evaluate every row on the same normalized state $\rho_{\rm dec}$ of
Appendix~\ref{app:readout}. The variational principle gives
\[
                 Mu\le\sum_i\tr(h_i\rho_{\rm dec}).
\]

Let $T$ be the heavy sources. Every row meeting $T$ contributes at most
one, and there are at most $g|T|$ such rows. Sum the first term of the
readout estimate over the other rows. Counting each source at most $g$
times, the two charges together, after division by $M$, are at most
\begin{align*}
 \frac{g}{M}\left(|T|+\frac8G\sum_x f(x)\right)
 &\le \frac{gN}{M}\left(\frac{4C_v}{\eta^2}+8\right)\frac qG\\
 &\le 4kgC_0\left(\frac{4C_v}{\eta^2}+8\right)\frac{\delta}{G}.
\end{align*}
Here we used Lemma~\ref{lem:meeting}, $\sum_x f(x)=Nq$ and
$N\le4kM$. Padded sources only increase the upper bound.

For the other terms put $a_r=\norm{P_r\psi}^2$ for an undeleted check.
A site supporting packets from $x$ has $F\mu_x(w)\ge1$ slots in
each role for $x$. The column sum is $F$, so there are at most $F$
such $x$. A check counted in $e_i$ has at least one endpoint supporting
a wire of $i$. There are at most two endpoints and at most $g$ rows
per visible wire. Thus a fixed check occurs in at most $2Fg$ of the
sums $e_i$, regardless of the number of paths using it in a permutation
argument. For $R_i$ the same count applies: the row is nonempty and all
its wires have a slot at $w_i$. Both assignments use only undeleted
checks by the choice of components.

Since $F^2Q^2=(FQ)^2$ is integral, each positive pair weight is at
least $1/(2NF^2)$, including a loop. The vertex weight is $1/(2NJ)$.
Consequently
\[
  \sum_{r\notin\D}a_r\le 2NJF^2\eps .
\]
Each of $\sum_i e_i$ and $\sum_i\norm{R_i\psi}^2$ over all-light rows
is bounded by $2Fg$ times this quantity. Write $Z=F^{kG}\ge1$.
By Lemmas~\ref{lem:projection} and~\ref{lem:readout}, the remaining
charge after division by $M$ is at most
\begin{align*}
 &\bigl(2Z+(1+2Z)100 kR F^6\bigr)
      \frac{2Fg\cdot 2NJF^2}{M}\,\eps\\
 &\qquad\le 302 kR ZF^6\cdot16kgJF^3\eps\\
 &\qquad=4832 k^2RgJ F^{kG+9}\eps \le C_G\eps .
\end{align*}
This uses $1+2Z\le3Z$ and $kRF^6\ge1$. Only the residual coefficient
incurs the exposure factor $F^{kG}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]\phantomsection\label{proof:main}
Use the exact rational $c$ of~\eqref{eq:ceiling}. All its parameters
depend only on $k,\Delta$, and $0<c\le1$. For any fixed $G$, the
deterministic procedure of Appendix~\ref{app:cost} implements the
following cases. If some scalar row is the identity then $Mu\ge1$ by
positivity; the weight-one identity output has $v=1$ and the completeness
premise is impossible. If there are no positive-arity rows and no
rejecting scalar, then $u=v=0$. Each scalar output has one occurrence
on one two-dimensional site with no overlap, within the given bounds.

Otherwise apply Proposition~\ref{prop:zero}. In particular the one-block
count is at most $N(J+F^2)$ by summing incidences, since every check
has at least one port. A check at one or two sites meets at most
$2(J+F^2)$ other checks. Greedy coloring therefore uses at most $\chi$
classes. Allow empty classes. The integer $s=GC_G$ is positive, and
the number $t=1+\chi s$ of aligned copies, their width, supports and
weights are exactly those specified in the construction. Repetition
leaves the number of checks and the overlap bound unchanged. The
encoded witness for zero works on every copy.

Take any state of the repeated system with cost $p$. Apply
Lemma~\ref{lem:reserve} to get $\delta+s\eps\le2p$. If
$\delta>\delta_0$, positivity gives $p\ge\delta/2>\delta_0/2\ge c$.
Otherwise purify the selected reserve state, retaining the other
registers as a reference. Lemma~\ref{lem:deletion} gives
\[
       Gu\le A_0\delta+s\eps\le 2(A_0+1)p .
\]
Thus $p\ge c\min(Gu,1)$ in both cases. Minimizing over all states gives
the asserted bound on $v$.
\end{proof}

\begin{proof}[Operator form of Corollary~\ref{cor:double}]
The reciprocal $D_*=1/c$ is a positive integer. Put
$j_*=\ceil{\log_2(2D_*)}$, so $j_*>0$ and $c2^{j_*}\ge2$.
For $u\ge b$ the spectrum of the output is bounded below by
$c\min(2^{j_*}b,1)$. Subtracting that scalar times the identity leaves
a Hermitian matrix with nonnegative spectrum. Since $2b\le c$ and
$2b\le c2^{j_*}b$, we obtain $K\succeq 2b\id$.
\end{proof}
\section{Complexity of the compact description}\label{app:cost}

A binary wire bound can hide exponentially many idle qubits. In the other direction,
a single count on the output tape can stand for a long list of scalar zeros. In
proving Proposition~\ref{prop:cost} we measure the instance by $L$, the length of
the \emph{original explicit list}, including its header. Fix $k,\Delta,G$ throughout.
Only the numerical step needs the input entry algorithm.

\subsection{From the input tape to the list of weights}

Code a natural number $z$ by the binary expansion of $z+1$, high bit first, preceded
by as many zeros as there are bits after its leading one. Counting the zeros determines
how many bits to read after that one. Use this code for $n,M$ and then, for each of the
$M$ occurrences, for its arity, the wire names in port order and its word length.
Append the word itself literally. In particular $M$, the total number of ports and
the sum of word lengths are each at most $L$.

\begin{lemma}\label{cost:tables}
A single polynomial-time emitter depending only on $k$ produces the compact tables
below. From these tables one can recover the ordered supports and exact rational
weights of the output, and in the active case the ordered input ports, colors and
slot counts, in polynomial bit time in $L$.
\end{lemma}

\begin{proof}
In the first pass, insert each new name in a sorted dictionary and count the
positive-arity occurrences, say $M_+$. Start a flag at zero and set it permanently
to one on seeing a scalar one. The dictionary now contains the $a_0$ distinct names
in increasing order. Write a header and two tables using the same integer code.
Prefix each table by its row count and each table row by its number of fields:
\begin{itemize}
\item the header: tag, $n,M$, flag. The tag is $1$ if the flag is set, otherwise
$0$ if $a_0=0$ and $2$ if $a_0>0$;
\item $a_0$ singleton rows giving the dictionary;
\item $M_+$ rows obtained by rewinding to the first occurrence and skipping scalars.
For arity $l>0$ write $l$, the $l$ zero-based dictionary ranks in port order and
the integer with binary expansion $1$ followed by the word.
\end{itemize}
Both tables are written for every tag. The sentinel preserves leading zeros and
even the empty word. All insertions and rank lookups can use linear scans and shifts:
there are $O(L^2)$ record visits, with $O(L+1)$ bits per record, including the
packed word. Counting, moving and writing these bits takes polynomial time. Bounds
on counts and lengths by $L$ and on arities by $k$ can be enforced before loops;
no loop runs to $n$.

The scalar words here are bits. If instead an entry algorithm is supplied for
empty supports too, the sole entry $z$ satisfies $z^2=z$. An approximation within
$1/4$ has real part above $1/2$ exactly for $z=1$. For real part $u_1/u_2$ with
$u_2>0$, require $u_1\ge0$ and $2|u_1|>u_2$; this optional conversion costs one
constant-precision read and linear bit work per answer. Tags $1,0$ give respectively
$\id,0$ on one qubit, each as a single check of weight one.

For tag $2$, replace ranks by dictionary entries, strip the sentinel and append
$M-M_+$ scalar zeros. This is a stable permutation of the input: the flag excludes
any other omitted word. Thus the restored tape has length $L$ and the same $H$,
including its denominator. One can check bounds, port distinctness and overlap by
pairwise comparisons and rerun the emitter to compare the entire stream. This
requires no test of membership in the promised literal language. Cache the dense
port lists. In restored order give each occurrence the least color in $1,\ldots,g$
not used by an earlier intersecting occurrence. Comparing all pairs of lists costs
$O(gk^2M^2)$ port comparisons even if repeated for every color. At most $\Delta$
colors are excluded; empty lists exclude none.

Try $m=2,3,\ldots$ until $m^2\ge a_0$. Since $1\le a_0$ we have $m\le2\sqrt{a_0}$
and $N=m^2\le4a_0\le4\min(n,L)$. Use row-major order on the square, placing rank
$x$ at quotient and remainder by $m$. Form $T=dP$. For each source count both signs of each
unit translation and unit shear modulo $m$, retaining coincidences and fixed points.
For each target other than the source add one if both occur in a common port list,
regardless of multiplicity. There are at most $(k-1)g$ such neighbors since all
occurrences using a given wire meet one another. Add enough loops for row sum $d$.
This takes $O(N^2(1+kM))$ visits and gives a symmetric matrix.

Start with $U_0=\id$, $V_0=0$ and compute
\[
 U_{i+1}=U_iT,\qquad V_{i+1}=dV_i+U_{i+1}\quad(0\le i<G),\qquad
 C=V_G,\quad E=C^2.
\]
Indeed $U_i=T^i$ and $V_i=\sum_{l=1}^i d^{i-l}T^l$, so $C=FQ$ and $E=F^2Q^2$.
Three nested counters per product accumulate each dot product from zero, at cost
$O((G+1)N^3)$ integer operations. Nonnegativity bounds partial sums by final row
sums, $d^i$, $i\,d^i$ and $F^2$ respectively. Each row and column of $C$ sums to $F$.

Use denominator $2NJF^2$. For each $w$ list $(w,0)$ for symmetry, then
$(w,1),\ldots,(w,g)$ for the colors, writing numerator $F^2$ each time. Then scan
pairs $(w,w')$ in lexicographic order with a separate pair tag, retaining
$w\le w'$ with $E_{ww'}>0$ and writing
$(2-\ind{w=w'})J E_{ww'}$. Use the distinct endpoints in increasing order, so a
loop has one port. Symmetry and row sums give $NJF^2$ units in each family.
These are precisely the weights in Section~\ref{sec:block}; repetition changes
neither order nor weight. Each row of $E$ has at most $F^2$ positive cells. Hence
there are at most $N(J+F^2)$ checks and at most $J+F^2$ incident to a site, giving
overlap at most $\chi-1$.

For an explicit tape bound put $S=L+1$. There are $O(S^2)$ records of $O(S)$ bits,
including unreduced weights, and $O(S^3)$ visits and arithmetic operations altogether.
On work tapes a comparison or addition takes linear time in the word width;
shift-and-add multiplication and long division take quadratic time. Even allowing
$O(S^2)$ steps per record in a full sweep for each visit gives $O(S^7)$ steps,
including counter updates, copying the list on changes and writing the result.
\end{proof}

\subsection{Selecting the exact entries}

\begin{lemma}\label{cost:trees}
Given the tables and a check index, one can write every entry of its local reject
and reflection as an arithmetic tree in polynomial bit time in $L$. The node count
per tree and the bit lengths of rational constants are bounded in terms of
$k,\Delta,G$ alone. Every other leaf names an entry of a positive-arity input projector.
\end{lemma}

\begin{proof}
The scalar cases use only $0,1,-1$. Otherwise read the indexed weight record.
Fix binary coordinates for $\F$. With $e=\log_2 F$, take the first monic irreducible
of degree $e$ in binary order (bit $i$ is the coefficient of $X^i$). Trial division
through degree $\floor{e/2}$ detects every factorization. Existence follows from the root count in
Appendix~\ref{app:encoding}, applied at this same degree.
Use bitwise addition modulo two and polynomial multiplication with remainder.
The qubit symbols are masks $0,1$ and $z_\ell$ has mask $\ell-1$.

Number digits from the least significant. Within role $\ell$ at $w$, slot $i$
of source $x$ has offset $\sum_{y<x}C_{yw}+i$ for $0\le i<C_{xw}$. Add
$(\ell-1)F$ for the role. A packet has $F$ base-$F$ payload digits in mask order
and then its label. Concatenate packets in offset order, then blocks in copy order.
This gives exactly $W=tRF(F+1)e$ bits per site. Enumerate both axes of the local
matrix by site digits in port order; there are at most $D=2^{2W}$ words on either
axis. All these coordinates use just prefix sums, quotient and remainder.

For a symmetry check, collect the packets on the selected sites separately for each
source and role. In each group require distinct labels and matching multisets of
\emph{whole} packets on the two axes. Pairwise comparisons suffice. If any test fails
the pass entry is zero; otherwise it is $1/\prod_b n_b!$, where $n_b$ are the group
sizes, including zeros. Indeed there is exactly one matching permutation in each
legal group. Subtract from the identity entry and store one signed rational leaf.
The numerator magnitude and denominator are at most $(2RF)!$ by the multinomial
formula, since at most $2RF$ packets occur.

For a color at $w$, unequal label arrays give zero. In a common array a duplicate
label within any source and role gives the identity reject. Otherwise scan the
positive-arity rows in order. Retain those of the requested color with $C_{xw}>0$
at the first port $x$: all other rows of this color are inactive. These first ports
are distinct, so the column sum leaves at most $F$ rows. For each, scan all $F^2$
seeds $(a,h)$ in lexicographic mask order. At every port find the first $G$ roles
offering label $a+z_\ell h$ in that source block. If any port has fewer, the factor
reject is zero.

On activation, read position $h$ of each matching packet. On each axis and at each
port try all $F^G$ polynomials of degree below $G$, evaluating at the chosen
slopes. Exactly one matches: distinct polynomials agree at fewer than $G$ points,
and the domain and range have equal size. Collect their coefficients of $X^{G-1}$
in port order as $\beta$, and the omitted evaluations and all untouched payloads
as $\xi$. This is a permutation: each top coefficient and the $G-1$ omitted values
determine the lower coefficients by the same root bound. Write $\mathcal B$ for
the qubit words of the row arity. With primes for the column, the factor reject
entry is the complement of the embedded pass with identity on the other coordinates:
\[
 \ind{\xi=\xi'}\bigl(\ind{\beta=\beta'}-B_{\beta\beta'}\bigr),\qquad
 B_{\beta\beta'}=\begin{cases}
 \ind{\beta=\beta'}-h_i(\beta,\beta')&\beta,\beta'\in\mathcal B,\\
 0&\text{otherwise}.
 \end{cases}
\]
Here $i$ is the position in the retained list, even if several words are identical.

Complement each factor to get a pass. Their product in scan order is the specified
joint pass: distinct rows have disjoint sources, and at a fixed role the requested
label and payload position determine the seed. Thus distinct activated factors use
disjoint payload registers in the fixed sector. To write a product entry, start the
empty product with a Kronecker delta and expand a first factor $B_1$ and tail $B_2$
as $\sum_y B_1(x,y)B_2(y,x')$, enumerating all $D_Y=F^{RF^2}$ payload words $y$
in role, slot and register coordinates. Complement the product to obtain the reject.

Each complement adds three nodes: a delta, a negation and an addition. A factor
pass thus takes at most $12$ nodes (one literal, three complements and the product
with a delta). Even duplicating every subtree, a product of $l$ passes takes at
most $n_l$ nodes, where $n_0=1$ and $n_{l+1}=1+D_Y(n_l+14)$: start the sum at zero
and charge a multiplication and addition per summand. Only $l\le F^3$ occurs. A
one-block reject therefore takes at most $n_*=n_{F^3}+3$ nodes. For repetition,
subtract from the identity entry the product of the $t$ pass entries on the
corresponding copies, starting at one. This takes at most $4+t(n_*+4)$ nodes.
The reflection $(\id-P_r^{[t]})-P_r^{[t]}$ doubles that bound and adds five.
This counts unary signs as well as binary operations. Each node may redo all scans
of the rows, sources and slots, using Lemma~\ref{cost:tables}; all other loops have
fixed bounds. Writing the node tags and addresses for all $D^2$ possible cells
therefore takes polynomial bit time.
\end{proof}

\subsection{Precision, arithmetic and endpoints}\label{proof:cost}

\begin{proof}[Proof of Proposition~\ref{prop:cost}]
Let $b'\ge0$ be the requested number of bits. For each tree put a budget $2$ on
an input leaf, $|a|$ on a rational $a/b$ with $b\ge1$, preserve budgets at a sign
or conjugation, add them at sums and use $2B_1B_2$ at products. If original entries
are read within $\tau\le1$, their approximations have modulus at most two since
orthogonal projections are contractions. Inductively a budget $B$ bounds the exact
and approximate moduli, and $B\tau$ bounds the error: at a product use
$\tilde x\tilde y-xy=(\tilde x-x)\tilde y+x(\tilde y-y)$.
To bound both kinds of tree by one constant $B_*$, start at $\max(2,(2RF)!)$
and iterate $B\mapsto2B^2$ once per node allowed by Lemma~\ref{cost:trees}.
With $D=2^{2W}$ as above, use precision
\[
 r_0=b'+\ceil{\log_2(DB_*)}=b'+O_{k,\Delta,G}(1),\qquad \tau=2^{-r_0}.
\]
The Frobenius norm of either error matrix is at most $DB_*\tau$, so its operator
norm is at most $2^{-b'}$. This applies to the full local matrices on all sectors;
tensoring with an identity and permuting ports preserve the bound. The exact
weighted average of the approximate rejects therefore approximates $K$ to the same
accuracy, without forming a global matrix. Scalar exits require no reads.

For each input leaf, scan to its occurrence and copy the original word $s_0$.
Write the arity $l$ in terminated unary ($1^l0$), the row and column bit strings
in port order, then $r_0$ and $|s_0|$ in terminated unary and $s_0$ literally.
The query has $3l+r_0+2|s_0|+3=O(L+b'+1)$ bits. Pay the promised reader's full
polynomial clock $T_0$ on this length for each leaf. Its answer has two signs and four
magnitudes (numerator and positive denominator for real part, then imaginary part).
Read each terminated unary bit length and reverse the indicated low-bit-first
payload. A tape reader writes at most $T_0$ bits. For a clocked bit-RAM reader
each step, including halt, pays at least the combined lengths of the registers,
input, output so far and list of addresses of nonzero memory bits. Thus even a
tape simulation takes $O((T_0+1)^3)$ steps: at most $T_0$
instructions, each allowing a sweep with a binary address comparison per record,
a copy of the updated configuration and a clock update. Each query,
including a repeated one, incurs the full cost of reading the query
tape and copying the answer.

Evaluate the trees from the leaves up in rational pairs. If two operands have
numerator magnitudes and denominators bounded by $2^a,2^b$, component addition by
cross multiplication needs exponent $a+b+1$, multiplication $a+b$. A complex
product uses four real products and two signed sums, so exponent $2(a+b)+1$
suffices even before cancellation. An exponent $a$ allows $a+1$ magnitude bits.
Reduce by Euclid and two exact divisions, also for zero numerators: if a nonzero
remainder $r$ follows divisor $v$, then $v\bmod r<v/2$ (split at $r=v/2$).
Thus only linearly many long divisions in the bit width are needed. The fixed node
bound keeps every width linear in one plus the largest answer width. Postorder
stack operations, sign changes, copying and framing the dense answers all take
polynomial time in $L+b'+1$, even with sequential searches for every operand.
There are $O(L)$ output checks at fixed parameters.

Finally $c=1/H_0$ with $H_0=\max(2/\delta_0,2(A_0+1))$ a fixed positive integer.
For $b=u_0/v_0$ with $u_0\ge0$, $v_0>0$, write the endpoint as
$c\min(Gb,1)=\min(Gu_0,v_0)/(H_0v_0)$. Two multiplications and one comparison
suffice. The two words require at most the input fraction's bit
length plus a fixed additive constant, and copying them costs linear time. This
applies in particular to $G=2^{j_*}$ in Corollary~\ref{cor:double}.
\end{proof}

\Needspace{5\baselineskip}
The Lean proof combines the promised entry reader and the numerical
evaluation in one clocked bit-RAM. It returns both approximations from
the compact description, the check index and $b'$ alone. On the active
branch it uses separate batches of queries for the projector and its
reflection, with a fixed precision guard for each. The polynomial bound
in $L+b'+1$ includes all reader calls.
\clearpage
\section{A bounded-overlap source for the shrinking promise}\label{app:source}

Here we justify the hardness assertion in \S\ref{sec:positive}. This circuit
reduction is independent of the packet walk. The threshold parameter $n$
counts the qubits in its \emph{input to the walk}, including the stated padding.

\subsection{The verifier and its wires}
Start with Quantum Circuit Acceptance: some witness is accepted with probability
at least $2/3$, or every witness is accepted with probability at most $1/3$.
We use the circuit definition of QMA with an explicit, polynomial-size verifier
over a fixed finite universal gate set of algebraic matrices, with clean ancillas
and one output bit (see \cite[\S14.3]{ksv}). Hardwiring the classical instance
into its uniform verifier gives this source problem. We allow Hadamard, phase
$\operatorname{diag}(1,e^{i\pi/4})$, controlled NOT, NOT, Toffoli and SWAP.
All gates act on at most three qubits.

Run an odd number $m$ of copies and compute majority reversibly into a fresh
output. A Boolean addition and comparison circuit, retaining intermediate bits
in clean scratch, uses $O(m^2)$ elementary gates. If $D_1$ is the acceptance
effect on one witness with initialized ancillas, the majority effect is
\[
  \sum_{\substack{z\in\{0,1\}^m\\ \sum_j z_j>m/2}}
  \bigotimes_{j=1}^m D_{z_j},\qquad D_0=\id-D_1 .
\]
In a product eigenbasis of $D_1$ each diagonal entry is a classical majority
probability. On NO every success probability is at most $1/3$; entangling the
witnesses cannot increase the largest entry. On YES use a product of good
witnesses. In either estimate the number $Z$ of wrong outcomes satisfies
$\E 2^Z\le(4/3)^m$, so the error is at most
$(2\sqrt{2}/3)^m\le e^{-m/18}$.

After each elementary gate move each acted-on wire by a SWAP into a distinct
fresh qubit and retire its previous location. These routing SWAPs are separate
steps and are not themselves rerouted. Track the final output location.
Count the fresh targets and the majority scratch among the initialized qubits.
If there are $D$ work qubits in total, prepend at least $D$ idle steps, acting
on no work wires. Write $T$ for the resulting step count. Pad with unused qubits
to $n=8(T+1)$, including the $T$ clock qubits below; $D\le T$ leaves room.

\subsection{The list and its normalization}
Use the legal unary clock words $1^j0^{T-j}$ for $0\le j\le T$ and virtual
sentinels $c_0=1$, $c_{T+1}=0$. Reject every adjacent $01$. At step $j$
use one projector, controlled on $c_{j-1}=1,c_{j+1}=0$, onto the span of
\[
    \frac{\ket0\ket x-\ket1 U_j\ket x}{\sqrt2}
\]
over a basis of the work ports of gate $U_j$; the first ket is bit $c_j$.
For an idle step the work space here has dimension one. Each of the $\ell$
initialized qubits has a distinct check time $s_i\in\{0,\ldots,\ell-1\}$.
Reject a one on that qubit when $c_{s_i}=1,c_{s_i+1}=0$. Reject output zero
when $c_T=1$.

There are $M=(T-1)+T+\ell+1\le 3T$ equally weighted occurrences. Each has
between one and six declared ports. A work wire meets at most one incoming
SWAP, one gate, one outgoing SWAP, one initialization and one output test.
A clock bit meets at most two format, three propagation, two initialization
and one output tests. Thus each occurrence meets at most $6(8-1)=42$ others.
The local projectors come from a fixed finite algebraic list. In particular
the entry assumption for numerical access holds.

\subsection{Bounds on arbitrary states}
A controlled clock flip preserves the number of adjacent $01$ pairs, since
its neighbors are $1,0$. The legal and illegal subspaces therefore reduce
the sum; on the illegal subspace the format terms alone cost at least one
before normalization. On the legal subspace undo the cumulative computation
at each time and write a unit vector as work amplitudes $x_0,\ldots,x_T$.
Let $P$ reject any incorrect initialization, $D_i'$ reject a one on initialized
bit $i$, and $Q$ be final rejection transported back to time zero. With
$E$ the raw energy,
\[
 E=\tfrac12\sum_{j=1}^{T}\norm{x_j-x_{j-1}}^2
       +\sum_{i=1}^{\ell}\norm{D_i'x_{s_i}}^2+\norm{Qx_T}^2 .
\]
The initialization tests have this form because their times lie in the idle
prefix. On YES a constant initialized history in this frame costs at most
$e^{-m/18}/(T+1)$ in the raw sum.

For NO, partition $P$ into orthogonal projectors $P_i$ according to the
\emph{first} incorrect initialized bit, so $P_i\preceq D_i'$. At every time
$j$, telescoping from the distinct $s_i$ and applying Cauchy--Schwarz gives
\[
\begin{aligned}
 \norm{Px_j}^2
 &\le 2\sum_i\norm{P_i x_{s_i}}^2
   +2T\sum_{h=1}^T\sum_i\norm{P_i(x_h-x_{h-1})}^2\\
 &\le (2+4T)E .
\end{aligned}
\]
Orthogonality avoids a factor $\ell$ in the second sum. Telescoping from
$T$ gives the same estimate for $\norm{Qx_j}^2$. The verifier's NO promise
implies $\norm{Q(\id-P)x}\ge\norm{(\id-P)x}/\sqrt2$ for all $x$. Hence
\[
 \norm x^2\le 5\norm{Px}^2+4\norm{Qx}^2 .
\]
Summing over time gives $1\le36(T+1)^2E$. Including the illegal subspace
and dividing by $M$, we get $u\ge 1/[108(T+1)^3]\ge n^{-3}$.

\subsection{Choosing the size}
For the fixed amplification factor, add a fixed number of initial idle
steps if needed to ensure $n\ge n_0$. Include them in $T$ throughout.
Increase the odd integer $m$ until $2^{\floor{m/18}}\ge n(m)^6$.
This comparison uses integers. Since $n(m)$ is polynomial in the circuit
length and $m$, logarithmically many repetitions in the circuit length
suffice, with constants allowed to depend on the fixed factor. The YES
energy after division by $M$ is then at most $n^{-6}$.
The source thresholds and list use the same $n$ on both sides of the
promise. Applying Corollary~\ref{cor:factor} gives a polynomial-time
reduction with the stated output thresholds. The argument does not require
preparing a ground state or computing its energy.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}